\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Classical CVP in Time 2\string^\{0.905n + o(n)\}},
  pdfauthor={Thijs Laarhoven},
  pdfsubject={Fractional counts of lifts and two distance windows},
  pdfkeywords={Closest vector problem, Euclidean lattices, discrete Gaussian sampling, parity filters}
}
\newcommand{\E}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}

\begin{document}
\title{Classical CVP in Time $2^{0.905n + o(n)}$}
\subtitle{Fractional counts of lifts and two distance windows}
\titlerunning{Classical CVP in Time $2^{0.905n + o(n)}$}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{15 December 2026}
\maketitle

\begin{abstract}
We propose a classical randomized algorithm for the exact Euclidean
closest vector problem on arbitrary rational lattices of rank $n$.
The proposed worst-case time and space bounds are $2^{0.905n+o(n)}$
up to polynomial factors in the input length, including preprocessing
for a single target.

We first search for nearby points in a projected lattice using nested
parity filters on a Gaussian sampling tree. If a level of this tree
is too expensive, its Gaussian mass gives us many representations of
an optimal point as a sum of two vectors in a common half-coset.
We count projected points with a weight that depends on the number
of admissible lifts and compare two distance windows. These counts
control the cost of constructing and scanning the two lists.
An accompanying program checks the numerical implications of the
rate estimates using rational arithmetic. The analytical arguments
still require independent review.
\end{abstract}

\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}
Given a lattice $\Lambda$ of rank $n$ and a target $t$, the exact
Euclidean closest vector problem (CVP) asks for a point $z\in\Lambda$
minimizing $\norm{z-t}$. If there are ties, any minimizer suffices.
We study the cost of solving a single instance, including all
preprocessing of the lattice.

\begin{theorem}[Proposed]\label{thm:main}
For every rational lattice basis of rank $n$ and rational target, a
classical randomized algorithm finds an exact Euclidean closest point
with probability at least $2/3$. Its time and space on every random
tape are bounded by $2^{0.905n+o(n)}\poly(B)$, where $B$ denotes input
bit length.
\end{theorem}

\paragraph{Strategy.}
Let $Y_s$ be the centered Gaussian mass and $Z_s$ the shifted mass
normalized so a nearest point has weight one. Logarithms in brackets
are base two divided by $n$. We first try to generate every relevant
label on a quotient and lift the labels exactly. Nested congruence
conditions retain restrictions on earlier levels of a Gaussian tree.
At width $s_i=2^{i/2}s$ the expected list size has exponent
\[
 [Z_{s_i}]-[Y_{s_{i-1}}]+O(2^{-i}).
\]
We choose the starting width so that an expensive level forces a large
shifted mass at a width where the centered mass still grows slowly.

\paragraph{How a second search uses this information.}
After another projection, let $z$ be the image of an optimal lattice
point. Each nearby projected label $p$ yields two children
$(z+p)/2$ and $(z-p)/2$ in a common half-coset. We sample this coset
uniformly and spend the multiplicity of the representations on filters
for two lists. A sorted scan of pairs recovers a closest point.
The analysis uses two nested distance windows. An improvement in
the bound on the number of parities needed for the first window can
compensate for a smaller second window.

\paragraph{Why count lifts fractionally?}
A projected label may admit many good full parities. Counting each
label with weight equal to a small power of that number lets us
filter the lift tables as well. A sampled full parity can lose the
optimal sum when we minimize the two children separately. We repair
this by occasionally solving a smaller exact CVP on the projected
sum. The same power controls the number of heap removals and the
number of distinct repairs. A constant number of recursive stages
suffices.

\paragraph{Proof guide.}
Sections~\ref{sec:geometry}--\ref{sec:leaf2} give the geometric and
sampling tools. Sections~\ref{sec:direct}--\ref{sec:budget} describe
the search, recovery, rate certificate and recursion. The geometric
argument uses a higher-moment refinement of a Gaussian transport bound,
proved in Appendix~\ref{sec:km}.

\subsection{Notation and input conventions}
Work in the span of the input lattice $\Lambda$, projecting the target
orthogonally. Rational calculations can retain ambient coordinates. Write
\[
 [X]=\frac{\log_2 X}{n},\quad \rho_s(x)=e^{-\pi\norm{x}^2/s^2},
 \quad Y_s(J)=\sum_{x\in J}\rho_s(x),
\quad G_s(J)=\ln Y_s(J),\quad y_s(J)=[Y_s(J)] .
\]
The denominator is always the original rank. We use $D_{J,s}$ for
the centered discrete Gaussian of width $s$ on $J$. Logarithms without
subscript are natural. Rates omit $\poly(B)$ and $2^{o(n)}$. Rounding
a number of bits by $O(1)$ has no effect on a rate.
A primitive section is the intersection with its real span. Quotients
are orthogonal projections. They are lattices for the sections used here.
All coset computations use integral coordinates in a rational basis.
The parameters in the sampling subroutines are local. In particular,
there $\delta$ denotes a distance and $H$ a work bound. The symbols for rank fractions and work bounds are local to each section.
We use the exact CVP and shifted Gaussian algorithms from~\cite{ADS},
the centered algorithms from~\cite{Kim}, the shift inequality of~\cite{RS}
and the even slicing estimate of~\cite{KM}. All geometric estimates apply
to the original input or its orthogonal projections.

\paragraph{Gaussian facts.}
The maximum of the Gaussian mass of a translate is attained at zero
by Poisson summation. Pairing opposite vectors gives
\[
 e^{-\pi\dist(t,J)^2/s^2}Y_s(J)
 \le \rho_s(J-t)\le Y_s(J),\qquad
 Y_s(J)=\frac{s^{\operatorname{rank}J}}{\det J}Y_{1/s}(J^*).
\]
In particular $Y_{as}(J)\le a^{\operatorname{rank}J}Y_s(J)$ for $a\ge1$.
For a section $F$, $Y_s(F)/Y_s(J)$ is nonincreasing in $s$. Differentiate the log ratio and use $\Cov(D_{J,s})\succeq\Cov(D_{F,s})$,
as justified below. These estimates also apply to rational Gram matrices.

\section{Selecting sections and widths}\label{sec:geometry}
All rates use $y_s(J)=\log_2Y_s(J)/n$ with the original rank $n$.
\subsection{Stable factors}
A lattice is stable if its determinant is one and all its sublattices
have determinant at least one. Its canonical factors are obtained by
iteratively removing a section of minimum determinant per dimension,
i.e.\ minimum $\det(D)^{1/\operatorname{rank}D}$ among nonzero sections.
Such a section exists by discreteness of exterior powers. Each factor is
a scale $\sigma$ times a stable lattice. The scales are nondecreasing by
multiplicativity of determinant on lifting. Duality reverses and
reciprocates the scales. In particular, if all factors of two successive
pieces have scales at most $a$, the same holds for the extension.
Indeed this is equivalent by duality to all sublattice determinants of
the scaled dual $aL^*$ being at least one. The latter property is closed
under extensions by projecting a sublattice to the quotient and
retaining its intersection with the section.

\paragraph{Geometric bounds.}
The following estimates use the symmetric
convex body bound of Lemma~\ref{lem:km}, derived from~\cite{KM}. For a stable rank-$d$ lattice $J$ we shall use
\[
 \mu(J)^2\le c_\mu d,\qquad
 \log_2\sum_{z\in J}e^{-\pi t\|z\|^2}\le d\,h(t).
\]
Take
$c=.09$, $c_\mu=3c$, $D=2\pi c$, and
\[
 h(t)=\frac{D}{4\ln2}\exp(-(t-1)/D)\quad(t\ge1),
 \qquad h(t)=-\tfrac12\log_2t+h(1/t)\quad(0<t<1).
\]
To obtain this choice, let $M(J)$ denote the second moment of the
uniform point in the Voronoi cell of a stable lattice. The even slicing
bound gives squared isotropic constant at most
$c$. Therefore $M(J)\le cd$.
Indeed maximize $M$ over stable rank-$d$ lattices by compactness.
If a proper nonzero section has determinant one, both factors are
stable and successive rounding gives the assertion by induction,
since conditional on the quotient the section class is uniform.
Otherwise small determinant-preserving deformations stay stable by
discreteness of exterior powers. The derivative of $M(e^{tH/2}J)$ at
zero for symmetric traceless $H$ is $\operatorname{tr}(H\operatorname{Cov}X)$
for uniform Voronoi $X$, by differentiating the nearest-distance
integral over a fixed fundamental domain. The minimizing label is
unique almost everywhere and belongs to a fixed finite set for small
$t$. Hence the covariance is scalar, proving the bound by slicing.
For any fixed class $z$ on the torus, two independent uniform classes
$U,V$ and $z-U-V$ are pairwise independent uniform classes. Their shortest
lifts have sum of expected squared norm $3M(J)$ and represent $z$.
Thus $\mu(J)^2\le3cd$.

To check the mass bound let $G(t)=\ln\sum_{z\in J}e^{-\pi t\|z\|^2}$
and $\Sigma$ be the covariance of this centered law. Its characteristic
function $\phi(u)=\mathbb E e^{2\pi i\langle u,X\rangle}$ equals a
positive ratio of dual shifted masses by Poisson summation.
The shifted covariance inequality on the dual shows
$\nabla^2\ln\phi(u)\succeq\nabla^2\ln\phi(0)=-4\pi^2\Sigma$.
Average $\phi$ on uniform classes modulo $J^*$, choosing shortest
representatives in the metric $\Sigma$. By orthogonality the result is
$e^{-G(t)}$, so Jensen's inequality gives
$G(t)\le 2\pi^2M(\Sigma^{1/2}J^*)$, defining $M$ also for
non-unit determinant using uniform probability.
The latter moment is at most $c\operatorname{tr}\Sigma$.
Indeed successive rounding bounds it by $c$ times the sum of the
squared canonical scales with multiplicity. For the $j$ largest
squared scales, their product is bounded by the product of the $j$
largest eigenvalues of $\Sigma$. At factor boundaries this follows
by lifting the quotient to $J^*$, whose corresponding quotient has
determinant at most one by stability, and applying the singular-value
volume bound to the induced map. At intermediate ranks use concavity
of the partial sums of log eigenvalues. Taking positive parts after
subtracting a threshold from the logs and integrating with weight
$e^t$ yields the claimed sum bound.
Thus $G(t)\le-DG'(t)$. At $t=1$ the dual log mass agrees, and
the two derivatives sum to $-d/2$ by Poisson summation, giving
$G(1)\le Dd/4$. Integration for $t\ge1$ and duality below one
give $h$. This function is decreasing, since
$u\exp(-(u-1)/D)\le1$ for $u\ge1$.

\subsection{Changing the metric to select a section}\label{sec:stretch}
Use $G(J)=\ln Y_1(J)$ and $C_J=2\pi\operatorname{Cov}(D_{J,1})$,
extended by zero off the span with projector $P_J$.
Poisson summation gives $C_J+C_{J^*}=P_J$ by differentiating twice.
For any section $U$, conditioning on the quotient and applying the
shifted covariance inequality of Regev and Stephens-Davidowitz~\cite{RS}
gives $C_J\succeq C_U$. Consequently $G(AJ)-G(AU)$ can only decrease
when $A$ is expanded along any direction. Indeed for
$A(t)=\exp(tee^{\mathsf T})A$, $\|e\|=1$, the derivative of
$G(A(t)J)$ is $-C_{A(t)J}[e]$, with $M[e]=e^{\mathsf T}Me$.

\begin{lemma}[Stretching]\label{lem:stretch}
Fix rational constants $0<\lambda<1$, $K>1$ and $t\ge1$, $B_0>t$
satisfying $2 h(t)\ln2/(1-t/B_0)<\lambda$.
Given a rational lattice $J$ of rank at most $n$ and a width $s$
with rational square, one can find a primitive section $D$ whose
canonical scales are at most $\sqrt{B_0}s$ and
\begin{equation}\label{eq:qstretch}
 y_s(J)-y_s(D)\le
 (1+1/\lambda)h(K)\frac{\operatorname{rank}J}n
 +\frac{\lambda}{1-\lambda}h(1/K)\frac{\operatorname{rank}U_0}n+o(1).
\end{equation}
Here $U_0$ is the canonical prefix of $J$ through scale $\sqrt K s$,
used only in the analysis. The running time is
$2^{n/2+o(n)}\operatorname{poly}(B)$ on every tape, with success
probability $1-o(1)$.
\end{lemma}
\begin{proof}
Divide by $s$ for the proof. Start with $H=J$ and $A=I$.
Stop at $H=0$. Otherwise sample a polynomial batch on $AH$. If
it does not span, replace $H$ by the saturated section given by the
inverse image of the span and restart. In the full-span case
estimate the least covariance eigenvalue of $M=C_{AH}$ on its span.
Stop with $D=H$ if the estimate is above $\lambda$.
Otherwise take a unit direction $e$ within $\delta/10$ of the
computed least direction in the current span and multiply $A$
on the left by $I+\delta ee^{\mathsf T}$ with inverse polynomial
$\delta$ specified below. In the analysis, every executed step has
$\|Me-M[e]e\|\le\delta$ and $M[e]\le\lambda+\delta$,
and at stopping $C_{AD}\succeq(\lambda-\delta)P_{AD}$.

\paragraph{Finite budget.}
Let $N=n+B+2$, and choose a polynomial $P\ge N$ so every nonzero
section of the original scaled lattice has determinant at least
$e^{-P}$. A lower singular-value bound suffices.
Put $T=10(n+1)(P+nN+1)$, $\delta=T^{-3}$, and cap the number of
steps at $2T/\delta$. All samples have norm at most $N$ except with
negligible probability by $\mathbb E e^{\pi\|X\|^2/2}\le2^{n/2}$.
Thus just before each stretch the determinant of $AH$ is at most
$N^n$ by the spanning condition. While $H$ stays fixed its determinant
in this metric is at least $e^{-P}$ and gains a factor at least $1+\delta/2$
per stretch by the determinant formula on the span, since the
squared projection of $e$ onto it is at least $3/4$. There are at most $n$ proper restrictions, proving
termination. Each restriction loses at most $N^{-2}$ of the current
Gaussian probability with high probability. Indeed split the batch
into $n+1$ groups of $N^4$ draws. As long as the span misses more
than this probability each group increases its rank except with
probability $e^{-N^2}$.

\paragraph{Tracking a comparison section.}
Keep $U\subseteq H$ in the proof, initially $U_0$. On a restriction
replace $U$ by its intersection with the new $H$. This loses at most
as much log mass in $AU$ as in $AH$. To see this, expand the
orthogonal complement of the new span to infinity in the current
metric. The log mass ratio $G(AH)-G(AU)$ cannot increase, and
dominated convergence gives the intersection masses in the limit.
After every operation replace $U$ further by the preimage in $U$
of the canonical prefix of $AU$ through $\sqrt K$.
Before any such further replacement all quotients of $AU$ have
determinant per dimension at most $(1+\delta)\sqrt K$ if the
operation was a stretch. On a restriction apply this upper bound
to the combined discarded quotient from before the intersection to
after the further replacement. It follows that the dual of every
combined discarded quotient has all scales at least
$1/((1+\delta)\sqrt K)$. The pieces discarded by the further
replacement alone have scales above $\sqrt K$.

During each stretch use the path $A(u)=\exp(uee^{\mathsf T})A$
for $0\le u\le\ln(1+\delta)$. Write $M=C_{A(u)H}$,
$B'=C_{A(u)U}$, $P'=P_{A(u)U}$, $c=M[e]$, $b'=B'[e]$,
$p=P'[e]$, $r=c-b'$ and $w=p-b'$. Then $r,w\ge0$.
The two potentials $G(AH)-G(AU)$ and $G((AU)^*)$
have derivatives $-r$ and $w$, respectively, the latter by
$G((AU)^*)=G(AU)+\ln\det(AU)$. Hence
\[
 \sum\int r\,du\le(\ln2)h(K)\operatorname{rank}J,\qquad
 \sum\int w\,du\le(\ln2)h(1/K)\operatorname{rank}U_0+o(n).
\]
For the first bound charge the initial quotient and all further
prefix cuts by the centered fiber upper bound, since all their
scales exceed $\sqrt K$ and the total rank is at most that of $J$.
For the second charge the final dual and the duals of all combined
discarded quotients. The latter are sections of the preceding dual
with quotient equal to the new dual. Their total rank, including
the final one, is $\operatorname{rank}U_0$, and the scale adjustment
$1+\delta$ changes the bound by $o(n)$.

\paragraph{One eigenvector estimate.}
If $Me=ce$ and $c\le\lambda$, then
\[
 b'\le\frac{cp}{p+c(1-p)},\qquad
 c\le (1+1/\lambda)r+\frac{\lambda}{1-\lambda}w.
\]
There is nothing to prove for $b'=0$, interpreting $0/0$ as zero.
Otherwise put $z=B'e/\sqrt{b'}$.
Cauchy--Schwarz gives $zz^{\mathsf T}\preceq B'\preceq M
\preceq I-(1-c)ee^{\mathsf T}$ and $\|z\|^2\ge b'/p$.
Thus $b'/p+(1/c-1)b'\le1$, proving the first bound.
For the second substitute the largest allowed $b'$.
It suffices that $1-p+q^2\ge q$ with $q=\lambda p/c\ge p$,
which follows from $(1-q)^2+q-p\ge0$.

Along the entire step the eigenvector residual is at most
$\tau=O(\delta)$ and $c\le\lambda+\tau$. Indeed every unit linear
form has uniformly bounded fourth moment by Gaussian maximality
under translation and completion of squares. Differentiating
$a^{\mathsf T}Me$ for unit $a$ gives bounded linear stretch terms
and a constant times the covariance of
$\langle a,X\rangle\langle e,X\rangle$ with $\langle e,X\rangle^2$,
also bounded. Now use $M\preceq(1+\tau)I-(1-c)ee^{\mathsf T}$
and divide the latter bound and $B'$ by $1+\tau$. Multiplying back
gives the second estimate with $r,w,\lambda$ increased to
$r+\tau,w+\tau,\lambda+2\tau$. The total step length is at most $2T$,
so the additive losses are $o(1)$. Integrate the estimate on $c$,
sum the $O(n/N^2)$ loss on restrictions, and use $G(D)\ge G(AD)$.
This proves~\eqref{eq:qstretch}.

\paragraph{Scales and implementation.}
Every quotient of $AD$ has normalized centered covariance at least
$(\lambda-\delta)I$ on its span by applying section covariance
domination to the dual. If the last canonical factor $W$ of $AD$
had scale at least $\sqrt{B_0}$, set
$F(u)=\ln\sum_{x\in W}e^{-\pi u\|x\|^2}$. Convexity yields
\[
 h(t)\ln2\cdot\operatorname{rank}W\ge F(t/B_0)
 \ge (1-t/B_0)(-F'(1))
 \ge \tfrac12(1-t/B_0)(\lambda-\delta)\operatorname{rank}W,
\]
a contradiction. Undoing $A$ can only reduce quotient determinants,
since the induced maps are contractions.

Estimate covariance by fresh samples to a sufficiently small constant
times $\delta$ in operator norm via entrywise estimates, the fourth
moment bound and median amplification. Numerical orthogonal
diagonalization to this accuracy suffices without an eigenvalue gap,
for example by Jacobi rotations on a largest off-diagonal entry.
Round the chosen ambient unit vector to dyadic coordinates $v'$
with error below $\delta/100$, and use the exact rational projector
$v'v'^{\mathsf T}/\|v'\|^2$. The numerical tolerances can be fixed
small enough to meet the residual and stopping conditions.
All updates thus have inverse polynomial accuracy with polynomial-bit
common denominators, and polynomial products have polynomial bit
length. Maintain sections by saturation in the fixed original chart,
using $\|Ax\|\ge\|x\|$ and the norm cutoff to bound sampled coefficients.
All sampling uses the original rational coordinates with squared width
$s^2$. The centered sampler and log mass estimates below can use failure
budgets inverse polynomial of any fixed degree. Global bit and work caps
then give the claimed bound, with $o(1)$ failure probability.
\qed\end{proof}
\paragraph{Centered sampling and log mass estimates.}
Use Kim's one-sample procedure~\cite[Theorem~4.3]{Kim} with
$\lceil\log_2(n+B+2)\rceil$ extra orthogonal integer coordinates.
Discard them after sampling. The expected cost is
$2^{n/2+o(n)}\operatorname{poly}(B)$, with negligible
total error for polynomially many calls. A rational square approximation
of a rectangular Gram factor by rounded $LDL^{\mathsf T}$ with relative
form error $2^{-(n+B+2)^2}$ suffices. The two centered laws agree up to
negligible error on the norm cutoff used above, and their tails are
negligible by the same exponential moment bound. Map back by the integer
coefficients.

To estimate $\ln Y_s(J)$ to inverse polynomial accuracy, start at a
sufficiently large polynomial-bit width $u\ge s$, where Poisson summation
gives $\ln Y_u(J)=\ln(u^{\operatorname{rank}J}/\det J)$ up to negligible
error. For instance take $u$ at least $n+B+2$ times the Frobenius norm
of the basis and bound the dual sum in coefficient coordinates.
Increase the inverse squared width by factors at most $1+1/n$ on a
geometric grid to $1/s^2$. For a precision increment $\Delta$ starting
at $1/w^2$ the ratio of successive masses is
$\mathbb E e^{-\pi\Delta\|X\|^2}$ with $X\sim D_{J,w}$.
This is at least $e^{-1/2}$ by Jensen and
$\pi\mathbb E\|X\|^2/w^2\le n/2$. Thus polynomially accurate empirical
averages and summation of the logs suffice on this polynomial grid.
Median amplification gives any required inverse polynomial failure
probability, and a polynomial multiple of the total expected time
as global cap gives the stated uniform time bound.

\subsection{Two widths and a section for the leaves}\label{sec:gap}
Write $y_s(J)=\log_2 Y_s(J)/n$ with the original rank $n$.
The increments $y_w(J)-y_{w/\sqrt2}(J)$ are nondecreasing in $w$.
Indeed the equal-parity sublattice of $J^2$ has mass
$Y_{w/\sqrt2}(J)^2$ by the midpoint bijection. Its mass ratio in
$J^2$ is nonincreasing by differentiation, since conditioning on
its cosets and applying the shifted covariance inequality makes the
ambient covariance at least the centered sublattice covariance.
The same monotonicity of increments holds for any fixed power
of $\sqrt2$ by summation.

\begin{lemma}[Two widths]\label{lem:gap}
Set $\eta=10^{-7}$. In time $2^{n/2+o(n)}\operatorname{poly}(B)$
one can find, with probability $1-o(1)$, a primitive section $F$ of
$L$, of rank $fn$ with $f<.22$, and a width $v$ with rational square
such that
\[
  Q=L/F,\qquad y_v(Q)\le\eta,\qquad
  \frac{\pi\mu(F)^2}{nv^2\ln2}\le\eta .
\]
If $f<.20$ the algorithm also returns a primitive section $G$ of $Q$
of rank $gn$, with $f+g\ge.22$, and a width $S=v2^{\ell/2}$ with
$294\le\ell\le 160(2\cdot10^9+1)-26$, satisfying
\[
  P=Q/G,\qquad y_{2^{13}S}(P)\le\eta,\qquad
  \frac{\pi\mu(G)^2}{nS^2\ln2}\le\eta .
\]
The lower bound on $\ell$ can be increased to any fixed integer
by increasing the upper bound by the same increment.
\end{lemma}
\begin{proof}
Start with $F=0$. While $f<.20$, choose $v$ with
$\eta/2\le y_v(Q)\le\eta$ and subject to the lower bound from
the preceding round, if present. Put $H=2^{80}$, $K=B_0=40$,
$N=2\cdot10^9$, and $s_i=H^iv$ for $0\le i\le N+1$.
For $1\le i\le N$ apply Lemma~\ref{lem:stretch} to $Q$ at $s_i$
with $\lambda=10^{-10}$ and $t=20$. Write $G_i$ for the resulting section, of rank
$g_in$, and set $P_i=Q/G_i$, $W_i=s_{i+1}$ and $S_i=2^{-13}W_i$.
The bounds are
\[
 y_{s_i}(Q)-y_{s_i}(G_i)\le\eta/16,\qquad
 \frac{\pi\mu(G_i)^2}{nS_i^2\ln2}\le\eta/16.
\]
Indeed $2h(20)\ln2/(1-20/40)<6\cdot10^{-12}$,
$(1+10^{10})h(40)+10^{-10}h(1/40)/(1-10^{-10})<3\cdot10^{-10}$
and the radius estimate by successive rounding gives at most
$\pi c_\mu 40\cdot 2^{26}/(H^2\ln2)$ in the stated units.
In particular $g_i>0$ since $y_{s_i}(Q)\ge\eta/2$.

Let $a_i=y_{s_i}(Q)-y_{s_{i-1}}(Q)$, so $0\le a_i\le80$.
Monotonicity of the increments on $G_i$ gives
\[
 y_{W_i}(G_i)-y_{s_i}(G_i)
 \ge y_{s_i}(G_i)-y_{s_{i-1}}(G_i)
 \ge a_i-\eta/16 .
\]
Summing over fibers with representatives of norm at most $\mu(G_i)$
in the section and pairing opposite points now gives
\[
 y_{W_i}(P_i)
 \le y_{W_i}(Q)-y_{W_i}(G_i)+\frac{\pi\mu(G_i)^2}{nW_i^2\ln2}
 \le a_{i+1}-a_i+3\eta/16 .
\]
The average of the first difference is at most $80/N=.4\eta$.
Select any $i$ with estimated quotient log mass at most $.70\eta$
at accuracy $.05\eta$. Then $y_{W_i}(P_i)\le.75\eta$.

If $f+g_i\ge.22$, return $G_i,S_i$. Otherwise add $G_i$ to $F$
by inverse image, replace $Q$ by $P_i$, and use $W_i$ as the next
lower bound on the width. If the new $f$ is at least $.20$, return
immediately with $v=W_i$. There are at most $n$ enlargements.
Squared radii add under lifting, and the successive lower bounds
increase by factors at least $H$. The accumulated normalized cost is
at most $(\eta/16)2^{-26}/(1-H^{-2})<\eta$. To increase the minimum
depth multiply every $s_i$, including $s_0$, by the same fixed power
of $\sqrt2$.

For the width search, start at the preceding lower bound or at a
sufficiently small dyadic width below the smallest input singular value.
Use a grid of ratio $1+\eta/100$, taking the first estimate at least
$.80\eta$ with accuracy $.05\eta$. Each step increases $y$ by at
most $\log_2(1+\eta/100)$. If $M\ge1$ bounds the original generator
lengths, their images span every quotient. Hence $\det Q\le M^{\operatorname{rank}Q}$
and $y_{2M}(Q)\ge1-f$ by Poisson summation. Thus $v\le4M$ throughout,
and all widths have polynomial bit length. Store accumulated sections
in the fixed original chart. Their radii are at most $M\sqrt n$ times
an absolute constant by the preceding bounds. This gives polynomial
bit lengths for their canonical integer forms by minor bounds, since
a lattice of radius $\mu$ has last successive minimum at most $2\mu$
and a size-reduced HKZ basis of lengths at most $2\sqrt{n+1}\mu$.
Use centered log mass estimates and a polynomial multiple of the
total expected time as a global cap. The sum of failure probabilities
is $o(1)$ by amplification over polynomially many calls. Abort also
on exceeding the stated bit, iteration or grid bounds.
\qed\end{proof}
\subsection{Quantitative projection at one width}\label{sec:project}
Let $s=v/2^{b/2}$ with integer $b\ge1$. Apply
Lemma~\ref{lem:stretch} repeatedly at width $s$, projecting away the
output and stopping at zero output. Let $F$ be the cumulative section,
$Q=L/F$, $x=\operatorname{rank}(F)/n$ and
\[
 \theta=y_v(L)-y_{v/\sqrt2}(L),\qquad A=\frac{\pi\mu(F)^2}{nv^2\ln2},
 \qquad J_0=y_s(Q),\quad u=y_v(L)-y_v(F),\quad R=y_v(Q).
\]
All canonical scales of $F$ are at most $\sqrt{B_0}s$ by closure under
extensions. For $K\ge B_0$ put $d(z)=1/2-h(2^{b-1}/z)$ and assume
$d(K)>0$. Then
\begin{align}
 x&\le\theta/d(B_0),&
 A&\le \frac{\pi c_\mu B_0}{2^b\ln2}\,x, \label{eq:sfrank}
\end{align}
\begin{equation} J_0\le (1+1/\lambda)(1-x)h(K)+\frac{\lambda}{1-\lambda}
 h(1/K)(\theta/d(K)-x)+o(1)\label{eq:sfmass}\end{equation}
\begin{align}
 u&\le J_0+b\theta-x\left(b/2-h(1/B_0)\right),&
 u&\le R\le u+A .\label{eq:sfr}
\end{align}
Indeed, for any section $D$ with scales at most $\sqrt{z}s$,
Poisson summation and the centered fiber upper bound on the factors
of $D^*$ yield
\[
 y_v(D)-y_{v/\sqrt2}(D)\ge d(z)\operatorname{rank}(D)/n .
\]
This difference is at most $\theta$, since the log mass difference
between a lattice and a section is nondecreasing with width.
Take first $D=F$, then $D$ the preimage of the canonical prefix of
$Q$ with scales at most $\sqrt K s$. This prefix has rank at most
$(\theta/d(K)-x)n$, proving~\eqref{eq:sfmass} by the zero output
case of~\eqref{eq:qstretch}. Successive rounding gives the radius.
Finally $y_v(L)-y_s(L)\le b\theta$ by monotonicity of dyadic
increments, while $y_v(F)-y_s(F)\ge x(b/2-h(1/B_0))$ by duality.
Summing centered upper bounds at $s$ and comparing the two fiber
bounds at $v$ gives~\eqref{eq:sfr}. The algorithm uses at most $n+1$
stretching calls, with bit and time limits justified as in
Lemma~\ref{lem:gap}.

For the choice $b=5$, $\lambda=.06$, $K=6.5$, $t=2.90$,
$B_0=3.47$, the covariance condition of Lemma~\ref{lem:stretch}
holds since $2h(t)\ln2/(1-t/B_0)<.0598$.
Rounding outwards in the three displays gives
\begin{align*}
 x&\le2.002\theta,& A&\le.1327x,\\
 J_0&\le.0002152+.0862(2.064\theta-x)+o(1),&
 u&\le J_0+5\theta-1.400x .
\end{align*}
\section{Shifted Gaussian lists at arbitrary widths}\label{sec:adsd}
Here we extend the range of the shifted sampler of Aggarwal, Dadush and
Stephens-Davidowitz~\cite{ADS}. Numbering in this section refers to their
arXiv version. Let $Q$ have rank $k\le n$, let $\delta=\dist(t,Q)$, and set
\[
 W_b(x)=e^{-\pi(\norm{x-t}^2-\delta^2)/b^2},\quad
 Z_b=\sum_{x\in Q}W_b(x),\quad
 M_b=\max_{c\in Q/2Q}\sum_{x\in c}W_b(x),\quad
 Y_b=\sum_{x\in Q}e^{-\pi\norm{x}^2/b^2}.
\]
\paragraph{Guarantee.}
For any $S>0$ and intensity $\alpha>0$ with
$\max(1,\alpha M_S)\le H\le 2^{O(n)}$, we can generate a list in
$2^{k+o(n)}H\poly(B)$ time, where $B$ is the input length.
Except with probability $2^{-\Omega(n^{6/5})}$ its counts are simultaneously
between two families of independent Poisson counts with respective means
$\alpha W_S(x)$ and $4\alpha W_S(x)$. Probabilities are compared in a joint coupling of the two families. We assume $B\le 2^n$ throughout the list algorithms.
Only the work cap needs $H$. This domination suffices for monotone coverage
and expected work estimates on ideal lists. We assume rational squared
width and polynomial-bit intensity or its base-two logarithm.

\paragraph{Batches.}
Use the same notation locally on any section of rank $d$, with the target
translated and projected into its span and local minimum distance $D$.
Put $h=\lceil n^{2/3}\rceil$. At widths $b\ge D/n^{20h}$, Theorem~4.7
and Definition~2.11 give a batch of at least $Z_b/M_b$ independent
samples of law $W_b/Z_b$, up to negligible joint error, in
$2^{d+o(n)}\poly(B)$ time. Indeed pad by $\lceil n^{4/5}\rceil+
\lceil\log_2(2+B)\rceil$ orthogonal integer coordinates of target zero.
Padding preserves $D$ and can only increase the batch guarantee by
factorization. In padded rank $a$ take $f(a)=a^{\lceil a^{9/10}\rceil}$.
Then $f(a)>n^{20h}$ eventually, the time is
$2^{a+O(\log a\log f(a))}\poly(B)$ and the error is $2^{-\Omega(a^2)}$.
Project away the padding. We use the joint guarantee on the length and the samples.
All algorithms on a section use rational Gram arithmetic. Equivalently,
for a square-basis presentation, use rational $LDL^{\mathsf T}$ with
rounded square roots and map the returned coefficients back to the
exact chart. Use a relative form error at most $2^{-P}$, where $P$
is polynomial in the chart size and $n$, chosen so that the absolute
error in every exponent on the retained range is below $2^{-n^2}$.
Such a choice follows from the singular-value bounds, the input
distances and the Gaussian tail cutoff stated below, also for the wider
calibration calls. The same rounding preserves exact comparisons
between distinct rational squared distances in the bounded range by
taking $P$ larger than their denominator bit bounds. The batch promise
has slack from padding. A constant factor in the number of batches
absorbs negligible changes to $Z_b/M_b$.

Only guaranteed initial segments of batches are needed.
In the small-width partition below we count just the first
$\max(1,\lfloor Z_b/(2M_b)\rfloor)$ draws for the lower bound on coverage, and
allow the algorithm to process the entire batch after the distance test.
For calibration we may use the first draw of each fresh batch.
Pairing about an optimum gives $Y_b\le Z_b$. Cauchy--Schwarz over parities
and the midpoint bijection give $Z_{\sqrt2 b}^2\le2^dY_bZ_b$. Hence
\[
 \E_{W_b/Z_b}\exp\left(\frac{\pi(\norm{x-t}^2-D^2)}{2b^2}\right)
 = Z_{\sqrt2 b}/Z_b\le 2^{d/2},
\]
where $t$ here denotes the local target.

\paragraph{Partition at small widths.}
Compute an exact HKZ basis once and exact distances as needed by
Theorem~2.13 and Corollary~6.5, amplifying by independent repetitions.
Amplify each CVP query of the dimension-preserving reduction separately.
Every recursive section is a translate of a prefix, which inherits HKZ.
Store a node by its fixed suffix in the initial basis. The minimum
squared distance in the original space increases by at most the square
of the largest original Gram--Schmidt length per cut, so all these suffixes have polynomial bit length by the
singular-value bound for the initial basis.
Stop at rank zero or $S\ge D/n^{20h}$. Otherwise let $R$ be the largest
Gram--Schmidt length and $r=R/n^{2h}$. As in Lemmas~5.5--5.6,
a proper prefix $J'$ of the current lattice $J$ has quotient minimum
at least $r$, and among its cosets at most
$2^{q+O((n/h)\log n)}$ have local squared distance below $D^2+r^2$,
where $q$ is the codimension. For $q<h$ the bound is $2^q$.

Indeed let $m_j$ be the first index with Gram--Schmidt length at least
$R/n^j$, $0\le j\le2h$. Use the prefix ending just before $m_j$.
If $m_{j-1}=m_j$ for some $1\le j\le h$, use this $j$.
Otherwise take $h<j\le2h$ with $m_{j-1}-m_j\le n/h$, so $q\ge h$.
In both cases $r^2$ plus half the prefix rank times the sum of its
squared Gram--Schmidt lengths is below $(R/n^{j-1})^2$ for large $n$.
Lemma~5.5 with indices $m_j,m_{j-1}$ and factor $n$ gives the bounds.
Along any path at most $n/h$ cuts have $q\ge h$. Thus there are at most
$2^{k-d+O((n/h)^2\log n)}$ nodes of rank $d$, by assigning equal shares
of a node's weight to its children, starting with unit weight.

\paragraph{Finding the relevant cosets.}
Call $x$ relevant if $\norm{x-t}^2-\delta^2\le n^2S^2$ in the original
instance. In a section containing $x$ its local excess can only decrease.
At a nonterminal node use widths $b_i=2^{-i/2}D/n^{4h}$, $1\le i\le h$.
They obey the batch promise, $b_i\gg nS$, and $b_i\ll r/n$
since nearest-plane rounding gives $D\le\sqrt d R/2$.
At each width draw $n^3 2^{\lceil n/h\rceil}$ batches.
Corollary~6.3 gives one $i$ with $M_{b_i}\le2^{3d/(4h)}Y_{b_i/2}$.
At that width the normalized mass of the parity of any relevant $x$
is at least $e^{-\pi n^2S^2/b_i^2}Y_{b_i/2}$ by pairing $x+2v,x-2v$.
Consequently the probability of missing any such parity is at most
$2^d e^{-\Omega(n^3)}$.

Discard samples with local squared distance at least $D^2+r^2$.
The exponential moment bound makes any such discard negligible.
Recurse on the distinct $J'$-cosets of the remaining samples.
If a sample has the parity of a relevant $x$, their half-difference
belongs to $J$ and has norm below $r$ by the midpoint identity.
It therefore lies in $J'$ by the quotient minimum, as in Corollary~5.4.
All relevant points thus reach disjoint terminal sections.
The expected count of irrelevant points in the upper Poisson family
is at most $4\alpha Z_S 2^{k/2}e^{-\pi n^2/2}$ by the same moment bound,
and $Z_S\le2^k M_S$.

\paragraph{Calibrating a terminal section.}
Write $Z_{b,j},M_{b,j}$ for its local quantities and $\delta_j$ for its
minimum distance in the original space, including the perpendicular
component. We need an estimate $\widehat Z_j$ within a factor two of
$Z_{S,j}$. Start at $b_0\ge S$ so large that
$Z_{b_0,j}=(1\pm .01)b_0^d/\det J$.
A polynomial-bit choice follows by taking $b_0$ larger than
$100n(1+D+\norm{U}_{\rm F})$ for basis $U$, since
$\norm{U^{-\mathsf T}v}\ge\norm v/\norm{U}_{\rm F}$ in orthonormal
coordinates and applying Poisson summation.
Increase inverse squared width by factors $1+1/(2n)$, clipping the last
step at $S^{-2}$. There are $P=\poly(n,B)$ steps. Each ratio of successive
masses is the expectation, under the preceding law, of
$e^{-\pi\Delta(\norm{x-t}^2-D^2)}$, with $\Delta$ the precision increment.
The exponential moment bound and Jensen's inequality give
$\E\pi(\norm{x-t}^2-D^2)/b^2\le d\ln 2$, so the ratio is at least $1/2$.
Use $O(P^2(n^2+\log(2+P)))$ samples per step and Hoeffding's inequality
for additive accuracy $1/(40P)$ throughout. Multiplication gives the estimate, even to relative error $1/10$.
For $P=0$ the starting estimate suffices. Rank zero has mass one.

\paragraph{Output and work.}
Set $\alpha_j=\alpha e^{-\pi(\delta_j^2-\delta^2)/S^2}$.
Draw a Poisson number of mean $2\alpha_j\widehat Z_j$ of fresh samples
at $S$ in section $j$. Conditional on successful calibration, Poisson
splitting gives the claimed bounds on means. Couple by independent
unit-rate Poisson processes per label. Each local parity is contained in
a global parity, so $\alpha_j M_{S,j}\le\alpha M_S$. In particular one may take exactly
$\max(1,\lfloor\alpha_j\widehat Z_j/(4H)\rfloor)$ samples from each
fresh reporting batch, truncating the last one as needed. This is at
most $\max(1,\lfloor Z_{S,j}/(2M_{S,j})\rfloor)$. Rounding the
estimate inside the floor down to a dyadic lower bound within another
factor two is harmless. Thus $O(n^2H)$ batches suffice except with
negligible Poisson tail probability. The dominating Poisson processes
can be drawn independently of all partition and calibration tapes,
using fresh marks for the reported counts.
Summing the rank bounds gives the stated work. Use work caps throughout.
Gaussian and Poisson tails permit polynomial-bit labels and counts.
Use $O(n^2+\log(2+B))$ guard bits with a sufficiently large constant
for rounding probabilities, splitting large Poisson means into unit-sized
or smaller parts. Extremely small means can be dropped at this precision.
The padded batch errors, rounding errors and other failure probabilities
remain $2^{-\Omega(n^{6/5})}$ after summation.

\section{Nested congruences in the Gaussian tree}\label{sec:tree}

Let $Q$ have rank $kn\le n$, let $t$ be a target, and fix a constant
depth $l\ge1$. Write $s_i=2^{i/2}s$, $Y_i=Y_{s_i}(Q)$,
$y_i=[Y_i]$, also for negative indices, and
\[
 \delta=\dist(t,Q),\qquad W_i(x)=
 e^{-\pi(\norm{x-t}^2-\delta^2)/s_i^2},\qquad
 Z_i=\sum_{x\in Q}W_i(x).
\]
Our aim is to report all desired labels $z$ with
$W_0(z)\ge 2^{-nu}$ for a fixed $u\ge0$. At an internal node the
required congruence on its output lets us impose a stronger one on
the two children. Its index can grow beyond $2^{kn}$.

\paragraph{The kernel schedule.}
The increments $\Delta_i=y_i-y_{i-1}$ are nondecreasing. To see
this, set $M=Q\oplus Q$ and take $H=\{(x,y)\in M:x-y\in 2Q\}$.
For any sublattice $H\subseteq M$, even of finite index, conditioning
on $H$-cosets and applying the shifted covariance inequality~\cite{RS}
gives $\Cov(D_{M,r})\succeq\Cov(D_{H,r})$. Thus $Y_r(H)/Y_r(M)$
is nonincreasing by differentiation. For the sublattice just defined
the ratio at $r=s_i$ equals $Y_{i-1}^2/Y_i^2$ by the midpoint
bijection.

Start with $K_{-1}=Q$. At step $i=0,\ldots,l-1$, choose a uniform
full-row-rank binary matrix with $d_i$ rows in basis coordinates of
$K_{i-1}$ and let $K_i$ be its kernel modulo two. In particular
$2K_{i-1}\subseteq K_i\subseteq K_{i-1}$. Set $D_{-1}=0$ and
$D_i=n^{-1}\sum_{a=0}^i d_a$. For the direct tree take $\xi=0$. For a half-coset tree
take $\xi=(y_{-2}-y_{-4})/2$, so
$0\le \xi\le\min(y_{-2}/2,\Delta_{-2})$ by monotonicity.
Choose the integer row counts from below within $O(1)$ rows of
\[
  d_0/n\simeq y_0-y_{-2},\qquad d_1/n\simeq\Delta_1+\xi,\qquad
  d_i/n\simeq \Delta_i\quad (i\ge2).
\]
Here the inequalities $d_i/n\le$ the respective right sides are
imposed exactly. All rates are at most $k$ since $\Delta_i\le k/2$.
Estimate each $y_i$ within $n^{-2}$, subtract $3n^{-2}$ from each
estimated rate, multiply by $n$, round down and clip to $[0,kn]$.
Now the index of $K_i$ in $Q$ is $2^{nD_i}$, with
$D_i=y_i-y_{-2}+\mathbf1_{i\ge1}\xi+O_l(1/n)$.
Uniform full-rank matrices can be obtained by rejection in expected
polynomial time since the probability of full row rank is bounded
below by an absolute constant, also for square matrices.

For every subset $U\subseteq\{0,\ldots,i\}$ of size $r$,
\begin{equation}\label{eq:treesubsets}
 \sum_{a\in U}d_a/n\le y_i-y_{i-2r}.
\end{equation}
Each selected position uses at most two increments. Position zero
uses $\Delta_{-1},\Delta_0$, position one uses at most
$\Delta_{-2},\Delta_1$, and the others each use their own increment.
All are distinct, and the $2r$ most recent increments dominate.
For any width $b$ the conditional
expectation of $Y_b(K_i)$ given $K_{i-1}$ is at most
$2^{-d_i}Y_b(K_{i-1})+Y_{b/2}(K_{i-1})$, since each nonzero
residue passes with probability at most $2^{-d_i}$.
Expanding this recurrence at $b=s_i$, choosing the second term on
$U$, gives
\[
 \E Y_{s_i}(K_i)\le
 \sum_{U\subseteq\{0,\ldots,i\}}
 2^{-nD_i+\sum_{a\in U}d_a}Y_{i-2|U|}
 \le 2^{i+1}2^{-nD_i}Y_i .
\]
Thus with probability $1-o(1)$ all kernels simultaneously satisfy
\begin{equation}\label{eq:treekernel}
 Y_{s_i}(K_i)\le 2^{\sqrt n}2^{-nD_i}Y_i .
\end{equation}
We use Markov's inequality and a union bound. The same chain may be
used at every node of a given depth and throughout all repetitions
with this schedule. All cosets and their uniform offsets can be handled
by integer normal forms on the fixed-depth chain.

\paragraph{Offsets and joins.}
The root coset is $Q$. At each node of depth $i<l$ with required coset
$r+K_{i-1}$ draw a fresh independent uniform $b\in Q/K_i$.
Give the children cosets $r+b+K_i$ and $r-b+K_i$, respectively.
For each pair of child occurrences $x,y$ with $x+y\in 2r+2K_{i-1}$
emit the midpoint, retaining duplicates. Bucketing by complementary
residues modulo $2K_{i-1}$ costs polynomial work per input and emitted
occurrence. The interval filter in
Section~\ref{sec:window} can be applied during the root join.
It saves output work at the root and leaves the counts of all
permitted labels unchanged.

For analysis imagine independent Poisson occurrences of mean
$\alpha_l W_l(x)$ for every label at each leaf, using only the
permitted coset. Define $\alpha_0=2^{nu}$ and the other multipliers by
\begin{equation}\label{eq:treemean}
 \alpha_i=2^{-nD_i}Y_i\alpha_{i+1}^2\qquad(0\le i<l).
\end{equation}
Conditionally on the required coset at a node, every permitted $x$
there has mean count $\alpha_i W_i(x)$. Indeed for the children
$x\pm h$, $h\in Q$, the first restriction fixes $b$ and implies the
second since $2(x-r)\in K_i$. The weight product is
$W_i(x)\rho_{s_i}(h)$. Each nonroot node has a marginally uniform
required coset by the uniform offset of its parent. Thus the expected
occurrence rate at level $i\ge1$ is
\begin{equation}\label{eq:treecost}
 [Z_i]+[\alpha_i]-D_{i-1}
  =[Z_i]-y_{i-1}+2^{-i}(u+y_{-2}-2\mathbf1_{i\ge2}\xi)+O_l(1/n).
\end{equation}
Indeed increasing $D_j$ by $\xi$ for every $j\ge1$ changes
$[\alpha_i]$ by $\xi(1-2^{1-i})$ for $i\ge1$, by~\eqref{eq:treemean}.
The net change from level two on is $-2^{1-i}\xi$, replacing
$y_{-2}$ by $y_{-4}$ in the half-coset bound.
The corresponding root rate before a final test is $[Z_0]+u$.
In particular $[\alpha_lY_{s_{l-1}}(K_{l-1})]\le
2^{-l}(u+y_{-2})+o(1)$ under~\eqref{eq:treekernel}.

\begin{lemma}[Coverage]\label{lem:cover}
Fix the kernels satisfying~\eqref{eq:treekernel}. Every desired
permitted root label $z$ occurs with probability at least
$2^{-O_l(n^{3/4})}$ over the offsets and Poisson leaves.
\end{lemma}
\begin{proof}
Put $\beta_i=\alpha_i W_i(z)$. Then $\beta_0\ge1$ and
$\beta_i=2^{-nD_i}Y_i\beta_{i+1}^2$. The slack
$U_i=[\beta_i Y_i]-D_i$ satisfies $U_0\ge y_{-2}$ and
$U_i=U_{i-1}/2+\Delta_i-d_i/n$ for $1\le i<l$. In particular
$U_1\ge y_{-2}/2-\xi\ge0$ when this level is internal.
All later slacks remain nonnegative.

In the normalized first moment for the root count at $z$, the
representation splits each node $x$ at depth $i$ into $x\pm h_v$
with independent $h_v\sim D_{Q,s_i}$. Keep only representations
with $|\langle w,x_a-z\rangle|/s_l^2\le n^{3/4}$ for every leaf $a$,
where $w=z-t$ and $x_a$ denotes its label. For $h\sim D_{Q,s_i}$ let
$V=\pi\langle w,h\rangle/s_i^2$ and $f(r)=\ln\E e^{rV}$. By tilted
covariance~\cite[Cor.~3.2]{RS}, $f''(r)\ge f''(0)=\operatorname{Var}V$.
As $2\langle w,h\rangle\le\norm{h}^2+\norm w^2-\delta^2$,
\[
 \tfrac12\operatorname{Var}V\le f(1)
 \le \pi(\norm w^2-\delta^2)/(2s_i^2)+\ln(Y_{i+1}/Y_i)=O(n).
\]
Chebyshev's inequality and the fixed tree size show that the retained
count $N$ has mean $(1-o(1))\beta_0$.

Expand $\E N^2/\beta_0^2$ using two independent representations of
$z$, dropping the truncation on the second. At each internal node
both representations must prescribe the same offset. Equivalently
the two left child labels differ by an element of $K_i$.
Indeed, once the ancestor tests agree the node has the same required
coset and canonical representative $r$ in both representations.
The factor for this event is $2^{nD_i}$ times its indicator.
By Poisson second moments the leaf factors are
$1+\mathbf1_{x_a=x'_a}/(\alpha_l W_l(x_a))$. Expand the latter
product over marked leaves $I$.

Fix the first representation. The second tree's congruences and
marked equalities cut out a lattice coset in its half-differences,
with squared norm
\[
 \sum_v\norm{h'_v}^2/s_{i(v)}^2
   =\sum_a\norm{x'_a-z}^2/s_l^2
\]
by repeated parallelogram identities. The real affine span fixes the
marked leaf labels. The cost of the closest real point in that span
is at least $\sum_{a\in I}\norm{x_a-z}^2/s_l^2$. Orthogonal
decomposition and Gaussian maximality at zero within the parallel
span bound the event probability by its homogeneous version times
$\prod_{a\in I}\rho_{s_l}(x_a-z)$. The homogeneous tree has root
zero, every left child at a split of depth $i$ in $K_i$, and all
marked leaves zero. Each marked leaf denominator now costs at most
$\beta_l^{-1}e^{2\pi n^{3/4}}$ by truncation.

It remains to bound this homogeneous probability multiplied by
$\prod_v 2^{nD_{i(v)}}$ and $\beta_l^{-|I|}$. Work recursively,
uniformly in the incoming displacement. If neither child subtree
is fully marked, the left-child test costs at most
$2^{nD_i}Y_{s_i}(K_i)/Y_i\le2^{\sqrt n}$ by centered maximality.
A fully marked child forces its root to be zero and fixes $h'_v$,
costing at most $2^{nD_i}/Y_i$. A wholly marked subtree thus costs
at most $1/\beta_i$ by~\eqref{eq:treemean} applied to $\beta$.
When just one child is fully marked the combined factor is at most
$2^{nD_i}/(Y_i\beta_{i+1})=2^{-nU_i/2}\le1$.
At the root $1/\beta_0\le1$. Summing over the constant number of
markings gives $\E N^2/\beta_0^2\le2^{O_l(n^{3/4})}$, as required
by Cauchy--Schwarz.
\qed\end{proof}

\paragraph{Using the analytic parameters.}
The truncation is only for the proof. A monotone coupling with
independent lower and upper Poisson families at the leaves suffices.
Using lower estimates for $y_i$ within $O(n^{-2})$ in
\eqref{eq:treemean} and rounding the final intensity up changes
the leaf multiplier by at most a constant factor. In evaluating
the weights one may replace $\delta^2$ by a known baseline $b$.
The root means are then multiplied by $e^{\pi(b-\delta^2)/s^2}$,
and the level-$i$ means by its $2^{-i}$ power. Baselines through
the first one in $[\delta^2,\delta^2+s^2]$ thus cost at most a
constant factor, and this first adequate one dominates the intended
lower tree. Constant inflation at leaves costs at most its $2^l$
power at the root. Conditional on good kernels, independent offsets
and batches in $\lceil 2^{n^{9/10}}\rceil$ repetitions cover any
fixed set of $2^{O(n)}$ desired permitted labels with probability
$1-o(1)$. The amplified failure for an individual label is
$\exp(-2^{\Omega(n^{9/10})})$, before work caps and coupling errors.

\section{A filtered leaf by enumerating the quotient}\label{sec:leaf2}
We use the shifted-list procedure of Section~\ref{sec:adsd}.
Let $Q$ have rank $kn\le n$, let $G$ be primitive of rank $m=gn$
with $g$ bounded below by a positive constant, and put $P=Q/G$.
Let $J\subseteq Q$ be a full-rank sublattice and fix an affine coset
of $J$ in $Q$. Put $K=J\cap G$. For target $t$ let $\delta_Q,\delta_P$
be the distances in $Q$ and in its quotient, respectively. We want
the two Poisson envelopes of means $\lambda_x,4\lambda_x$ on permitted
labels, where
\[
  \lambda_x=\alpha\exp(-\pi(\|x-t\|^2-b)/S^2),\qquad
  b\le\delta_Q^2+S^2 .
\]
Take $0<\theta,\eta\le .01$ with $W=S/\sqrt\theta$. Suppose
\[
 y_W(P)\le\eta,\qquad
 \frac{\pi\mu(G)^2}{nS^2\ln 2}\le\eta,\qquad
 Y_{S/\sqrt2}(K)\le V,\qquad [\alpha V]\le\eta ,
\]
where $V$ is a known upper bound with polynomial-bit logarithm.
In particular one can take a certified upper estimate for
$Y_{S/\sqrt2}(J)$, or a proposed bound on it and charge failure of
that bound separately. The projection of $J$ need not be all of $P$.

\paragraph{Projected labels.}
Compute $\delta_P$ by exact CVP and generate a list on $P$ at width $W$
with multiplier $2^{4\theta n}$. The normalized maximum parity mass is
at most $Y_W(P)$. Indeed for $z$ closest in one parity and $x$
in that parity, the midpoint belongs to $P$. The parallelogram
law and $\|z-t_P\|\le\|x-t_P\|$ give
$\|x-t_P\|^2-\delta_P^2\ge\|(x-z)/2\|^2$. Sum over $x$ in that parity. Thus the work
rate is at most $k-g+4\theta+\eta$. Deduplicate and retain
the projected labels $p$ satisfying
\[
  e_p=\pi(\|p-t_P\|^2-\delta_P^2)/(nS^2\ln2)\le3 .
\]
A one-sided numerical comparison may also keep labels up to
$3+1/n$. This costs a constant factor. There are at most
$2^{(3n+1)\theta}Z_W(P,t_P)$ retained labels and each required label
has lower Poisson mean at least $2^{\theta n}$ in the projected list.
All are found except with superexponentially small probability.
For every retained label solve the affine lift equations in integer
coordinates, skipping an empty fiber. Otherwise the perpendicular
residuals in that fiber form a translate $r+K$ inside the span of $G$.
Their desired means are $\beta_p\rho_S(x)$ for $x\in r+K$, with
$\beta_p=\alpha\exp(\pi(b-\delta_P^2)/S^2)2^{-ne_p}$.
In particular $\beta_pV\le e^\pi 2^{2\eta n-ne_p}$ by the covering
bound on $G$. The total upper mean omitted by the cutoff is at most
\[
 4e^\pi 2^{(g/2+2\eta-3(1-\theta))n} Z_W(P,t_P)
 \le 4e^\pi 2^{(k-g/2+3\eta-3(1-\theta))n},
\]
using $Y_S(K)\le 2^{m/2}V$ and $Z_W(P,t_P)\le 2^{(k-g)n}Y_W(P)$.
This costs less than $2^{-1.8n}$ in coupling error for large $n$.

\paragraph{Independent samples in a fiber.}
Choose a dyadic $S\le h<2S$ and put
$\Lambda=(K\times\{0\})+\mathbb Z(r,h)$ in rank $a=m+1$.
Summing by height gives $Y_{S/\sqrt2}(\Lambda)\le2V$, so
$Y_{\sqrt2/S}(\Lambda^*)\le\Theta=2V\det\Lambda(\sqrt2/S)^a$.
Choose $q=2^j$ with $q\ge 100(2j+1)\Theta$ and
$q\le\operatorname{poly}(n,B)\Theta$. The random index-$q$
extension $\Gamma$ of $\Lambda$ from~\cite[Lemma~3.1 and proof
of Theorem~3.3]{Kim} satisfies
\[
 \mathbb E(Y_{\sqrt2/S}(\Gamma^*)-1)\le(2j+1)\Theta/q .
\]
With probability at least $3/4$ this dual mass including zero is
at most $1.1$. Test it by estimating the zero probability of
$D_{\Gamma^*,\sqrt2/S}$ to additive error $.02$ using independent
calls to~\cite[Theorem~4.3]{Kim}, and accept an estimate above $.8$.
With polynomially many draws and attempts, failure has probability
$e^{-\Omega(n^2)}$, and an accepted extension satisfies
$Y_{\sqrt2/S}(\Gamma^*)<1.5$. The rate for finding it is $g/2$.

Put $D=S^a/\det\Gamma$. Poisson summation gives
$D\le Y_S(\Gamma)\le 1.5D$. Use fresh independent batches
from~\cite[Theorems~2.6 and 5.9]{Kim} at $S$ on this extension,
which satisfies the length promise. Set the accuracy parameter
to $n^3$ where required, use batches of order $2^{a/2+o(a)}$,
and charge expected work to the global cap. Report the first
$\operatorname{Pois}(2\beta_p D e^{\pi h^2/S^2})$ independent
samples, retaining only points of the exact form $(x,h)$ with
$x\in r+K$. The Poisson length is drawn independently of all samples.
Conditional on the chosen extension, Poisson splitting gives independent
counts of means between $\beta_p\rho_S(x)$ and $2\beta_p\rho_S(x)$.
Independent unit-rate Poisson processes per label couple these counts
to fixed lower and upper envelopes, even after averaging the extension.
Since $D\le2^{a/2}V\operatorname{poly}(n,B)$, each retained projected
label costs rate at most $g/2+2\eta$, including the first partial
batch. Use the same rational Gram approximation and precision conventions
as in Section~\ref{sec:adsd}, mapping the extension and membership tests
by integer coefficients. The strict dual test thresholds absorb the
negligible perturbation. Poisson tails and the errors of all primitive
calls sum to $2^{-\Omega(n^{6/5})}$ with the stated amplifications.

\paragraph{Resulting rates.}
The direct work rate is at most $k-g/2+4\theta+3\eta$.
For targets translated by a uniform half-coset of $Q$, the projected
half-coset is uniform in $P/2P$. The ternary collision estimate gives
$\mathbb E Z_W(P,t_P)\le(3/2)^{(k-g)n}Y_W(P)$.
The logarithm of the expected work divided by $n$ is therefore at most
\[
 \max\{k-g,\ (k-g)\log_2(3/2)+g/2\}+4\theta+3\eta+o(1),
\]
up to polynomial input factors. These bounds use unconditional projected
counts, with independently imposed work caps for invalid guesses.
No independence of labels sharing a random projection event is needed,
because the entire deterministic projected window is enumerated before
the fresh reporting batches are drawn.

\section{List costs and the direct search}\label{sec:direct}
Use the following fixed constants, with a little room for rounding,
\[
   \eta=10^{-7},\qquad \delta=.09502,\qquad c=\log_2(3/2)<.584963 .
\]
For a lattice of rank $kn$, $Z_s$ always uses the true minimum. List
tolerance $u$ means including all labels with
$\pi(\|x-t\|^2-\dist(t,Q)^2)/(ns^2\ln2)\le u$.

\subsection{The cost of a level}
On a tree starting at width $s$ with tolerance $u$, set
$y_i=[Y_{s_i}]$, $z_i=[Z_{s_i}]$, $\alpha_0=2^{un}$ and
$a_i=[\alpha_i]$. The nested schedule of Section~\ref{sec:tree}
uses $\xi=0$ on a direct tree and $\xi=(y_{-2}-y_{-4})/2$ on
a half-coset tree. The root costs $z_0+u$ before an optional final
filter. By~\eqref{eq:treecost} the expected occurrence rate at
subsequent levels is at most
\begin{equation}\label{eq:ci}
 C_i=z_i-y_{i-1}+2^{-i}(u+y_{-2}-2\mathbf1_{i\ge2}\xi)+o(1),
 \qquad i\ge1 .
\end{equation}
This holds also with $z_i$ the logarithm of the average normalized
mass for a uniform half-coset. The shift is then chosen before the
tree. The recurrence follows by conditioning on each target, then
averaging the first moment. The constants for Poisson domination
and the number of nodes have rate zero.

\paragraph{The half-coset estimate.}
For a fixed target $b$ and uniform $p\in Q/2Q$ let
$\overline Z_i=\E_p Z_{s_i}(Q+p/2,b)$. The two estimates we use are
\begin{equation}\label{eq:parities}
 Z_{i+1}^2\le2^{kn}Y_i Z_i,\qquad
 \overline Z_{i+1}^2\le
 \min\{2^{kn}Y_i,(3/2)^{kn}Y_{i+1}\}\overline Z_i .
\end{equation}
The first follows by Cauchy--Schwarz on parities and the midpoint
bijection. It implies the first average estimate by Cauchy--Schwarz.
For the second let $\delta_p$ be distance from $b$ to its half-coset
and set $w(z)=\exp(-\pi(\|z/2-b\|^2-\delta_{\bar z}^2)/s_{i+1}^2)$
on $Q$, with $\bar z=z\bmod 2Q$. Then
$\sum w=2^{kn}\overline Z_{i+1}$ and $\sum w^2=2^{kn}\overline Z_i$.
Apply Cauchy--Schwarz to the sums in the $3^{kn}$ classes modulo $3Q$.
Any ordered collision can be written uniquely as $(a+2h,a-h)$ and
\[
 w(a+2h)w(a-h)=\rho_{s_{i+1}}(h)w(a)w(a+h).
\]
Both parities are preserved. Cauchy--Schwarz on the sum over $a$
gives the claim. In particular $\overline Z_i\le 2^{ckn}Y_i$
by monotonicity of the normalized mass.

\paragraph{Choosing the phase of a grid.}
Put $D'_i=[\overline Z_i]-y_{i-1}$ and $\Delta_i=y_i-y_{i-1}$.
From~\eqref{eq:parities},
\[
 D'_i\le ck+\tfrac12\Delta_i,\qquad
 2D'_i\le k+D'_{i-1}-\Delta_{i-1}.
\]
Choose the dyadic grid to pass within $o(1)$ in normalized
log-mass increment of $a=2(1-c)k/3$. This is possible since
$\Delta$ is continuous and nondecreasing from zero to $k/2$.
Up through this grid point use the first inequality and afterwards
use the second inductively. This gives
\begin{equation}\label{eq:align}
 D'_i\le(1+2c)k/3+o(1)<.72331k+o(1).
\end{equation}
A grid search with inverse polynomial spacing in log width works
by the Lipschitz bound on $y$, with endpoints from singular-value
bounds for the lattice and its dual. A grid point can then be taken
as the root in any interval whose endpoints have ratio $\sqrt2$.

\paragraph{End of the tree.}
Apply Lemma~\ref{lem:gap} to the original lattice $L$. Denote its
initial width by $v_0$, the discarded section by $F_0$ of rank $fn$
and the quotient by $Q_0$. When $f<.20$, the supplied large section
$G$ and terminal width $S$ allow us to end a tree at any
$S'\in[S/\sqrt2,S]$ on its own grid. We will also project out
a section of $G$. Then use its remaining projection as the large
section, so that the terminal quotient $P=Q_0/G$ stays unchanged.
The radius of the remaining projection cannot increase.

For all trees below the remaining large section has rank at least
$.020n$, the terminal depth $l$ is at least $13$, and
$u+y_{-2}\le 1.6$. Thus $a_l+y_{l-1}-D_{l-1}<.000199$ eventually.
At the leaves take $V$ from the centered kernel bound in
Section~\ref{sec:tree}, allowing $o(n)$ slack in the logarithm.
Use Section~\ref{sec:leaf2} with its local constants
$\theta=2^{-26}$ and $\eta_{\rm leaf}=.0002$.
The direct leaf rate is at most
$1-f-g/2+.001\le .891$, with $g=\operatorname{rank}(G)/n$
before any additional projection. The half-coset leaf rate is at
most $.641$ by the additional step below, since
$\operatorname{rank}(P)\le .78n$.
One can check the bound on $K$ with an extra centered mass estimate
at rate at most $.5$ and stop an exceptional tree. The exceptional
probability is charged to coverage. The computation can equally
use the proposed $V$ and cap the number of trials in the dual test.

\paragraph{Unknown minimum.}
If needed, solve exact CVP on $P$ to get the projected squared
minimum $b_P$. The squared minimum in the current problem on $Q$
lies between $b_P$ and $b_P+\mu(G)^2$, using the large section
before the extra projection. Try baselines $b_P+j s^2$, in increasing
order from $j=0$ up to $\lceil n S^2/s^2\rceil+1$. The ratio of widths
is bounded by a fixed constant. Use the same squared baseline throughout
the tree and repeat for coverage at each guess. Keep the whole root
list at the first guess reporting a label of squared distance at most
the guess. This recovers the true minimum and covers the prescribed
window with high probability. No smaller baseline can pass. At the
first adequate guess the overshoot gives a factor at most $e^\pi$ at
the root, and all earlier guesses have lower intensities. Compare
only through that guess, charging a miss as a failure. When the main
root is filtered we first obtain the minimum with a separate unfiltered
tree of zero tolerance at a narrower grid point. This requires only
one baseline search per target.

\paragraph{One further projection for a random half-coset.}
For a uniformly translated half-coset we can lower the first term
$k-g$ in the leaf bound. The following construction supplies both
$\delta_P$ and the entire projected list through tolerance
$3\cdot 2^{-26}$ at width $W=2^{13}S'$ for $S'\in[S/\sqrt2,S]$.
It is also used for the preliminary computation of $\delta_P$
in a half-coset baseline search. Write $h=\operatorname{rank}(P)/n
\le .78$. Throughout, use the original denominator $n$.
For $h\le .60$ the unmodified projected enumeration suffices.

Otherwise apply Lemma~\ref{lem:gap} once more to $P$, using the
same rank cutoffs $.22n,.20n$, accuracy parameter $2\eta$ and
initial lower bound $W$ on the first width. The proof still applies since
$y_W(P)\le\eta$, the rank remaining before each width search
exceeds $.40n$, and the terminal section, if needed, has rank
at least $.020n$. Denote the discarded section by $F'$ of rank
$dn<.22n$ and the quotient by $P'=P/F'$. This construction is
independent of the target and the random half-coset. At the resulting
width $v'\ge W$ enumerate on $P'$ through tolerance
$u'=3\cdot 2^{-26}+2\eta$. Every desired label on $P$ projects
into this list, by the covering bound for $F'$ at $v'$ and
$W\le v'$. The projected translation is still a uniform half-coset.
The geometry and all kernel chains are computed once for each
width, before sampling the translates. When using the shifted-list
procedure for a tolerance $u$, use multiplier $n^3 2^{nu}$ so that
the probability of missing a specified label in the lower envelope
is at most $e^{-n^3}$.

If $d\ge .20$, find the minimum on $P'$ by amplified exact CVP
and use Section~\ref{sec:adsd} directly, at rate
$h-d+u'+2\eta+o(1)<.581$. Otherwise use the tree at $v'$ with
the ordinary leaf of Section~\ref{sec:leaf2}, without further recursion.
For rank fraction $h-d$, the inequalities for $D'_i$ give
$D'_i\le (1+c)(h-d)/2$ on any grid. Insert $D'_{i-1}\le
c(h-d)+\Delta_{i-1}/2$ in the binary recurrence.
By~\eqref{eq:ci} the internal rates are below $.620$,
and the root rate is at most $c(h-d)+u'+2\eta+o(1)$.
The original leaf bound applies with terminal quotient rank at most
$(h-.22)n\le .56n$ and second term at most $ch$.
Including its baseline solve the leaf rate is below $.562$.

Deduplicate the projected list. For each label compute its best
lift and enumerate all lifts through tolerance $3\cdot 2^{-26}$
relative to that fiber's own minimum at width $W$. This costs
rate at most $d+4\cdot 2^{-26}+\eta+o(1)$ by
Section~\ref{sec:adsd}, since $y_W(F')\le y_W(P)\le\eta$.
If necessary, first discard any spurious projected labels outside
the requested projected window using its known minimum.
The average number of distinct projected labels has rate at most
$c(h-d)+u'+2\eta+o(1)$ by~\eqref{eq:parities}.
The combined lift rate is therefore below $.549$.
The shortest lift found gives the exact $\delta_P$ and the original
distance cutoff removes all extra labels. All estimates are first
moments over the uniform half-coset, with no conditioning on success.
The other term in the original leaf bound is unchanged and at most
$c+ .001$. Thus $.641$ covers both the half-coset leaf and its
auxiliary projected minimum search.

\subsection{The direct search and the first expensive level}
At the output of Lemma~\ref{lem:gap} let $k_0=1-f$.
For $f<.20$ we may move the starting width down by any factor in
$[1,\sqrt2]$. Write $v_0$ for the resulting width and keep $S$ fixed.
The accumulated radius estimate in the proof of that lemma is less
than $\eta/2$ before this move, and the centered mass can only decrease.
The upper bound on the depth can increase by one.

For $f<\delta$, choose the direct grid to pass within $o(1)$ in
centered increment of $\delta-f$ on $Q_0$, as in~\eqref{eq:align}.
Use its point in the above interval as $v_0$. The desired increment
lies below $k_0/2$. For the other cases take the original width.
Try the projected list at $v_0$ of tolerance $\eta$. It contains the
projection of an optimum by the covering radius of $F_0$.
If $z_0\le k_0-\delta$, exact CVP in $F_0$ per occurrence costs
expected rate at most $1-\delta+\eta$. If $f\ge .20$ generate the
list directly by Section~\ref{sec:adsd}, at rate at most $k_0+2\eta$.
Here and below direct uses of that procedure include an amplified
minimum computation and a polynomial factor $n^3$ for simultaneous
coverage. If $f<.20$ use the nested tree with terminal width
$S'\in[S/\sqrt2,S]$ on its grid.

If $z_0>k_0-\delta$, use the initial paired search of
Section~\ref{sec:initial}. Otherwise put $c_i=z_i-y_{i-1}$. In the
direct tree the one-target inequality in~\eqref{eq:parities} gives
\[
             2c_{i+1}\le k_0+c_i-\Delta_i .
\]
When $f\ge\delta$, this propagates $c_i\le1-\delta$. For $f<\delta$
it propagates this bound up to $o(1)$ from any successful level
at or beyond the chosen grid transition. Consequently either the
direct costs fit $1-\delta+\eta+o(1)$, or some internal level at
or before the transition satisfies $c_i>1-\delta$. Indeed, if the
transition is at or below the root, propagate directly from the
root. Otherwise take the first violation through the transition.
At its \emph{own} width $v=2^{i/2}v_0$ we have
\begin{equation}\label{eq:fail}
 \theta=y_v(Q_0)-y_{v/\sqrt2}(Q_0)\le\delta-f+o(1),\qquad
 [Z_v(Q_0,t_0)]>1-\delta+y_v(Q_0)-\theta,
\end{equation}
where $t_0$ is the projected target. This joint estimate will set the
initial window loss.

The width is far from the leaves. For $v\ge S/2^7$, the two fiber
bounds and $\ln Y_{1/s}(G^*)\le\pi\mu(G)^2/s^2$ give
\[
 \theta\ge g/2-3\eta S^2/v^2\ge (.22-f)/2-3\eta 2^{14}>\delta-f.
\]
Thus $v<S/2^7$. All subsequent root widths are at most $v$.
The expensive level is used only in the analysis. Run separate
capped attempts for every possible level. No estimate of the shifted
mass is needed.

\section{Windows and exact recovery}\label{sec:window}
\subsection{Projecting at the first expensive level}
First consider~\eqref{eq:fail}. Apply the procedure in
Section~\ref{sec:project} with $b=5$ to $G$ at width $v$, and
write $D$ for its output, of rank $xn$. The increment for $G$ is
at most $\theta$ by section covariance domination. Use the inverse
image of $D$ in $L$ as the full discarded section $F$, and put
\[
 a=f+x,\qquad k=1-a,\qquad Q=Q_0/D,\qquad
 A=.1327x+\eta,\qquad u=y_v(Q_0)-y_v(D).
\]
The scalar $a$ denotes a rank fraction. The normalized squared
covering cost $\pi\mu(F)^2/(nv^2\ln2)$ is at most $A$ by
successive rounding. For $r>0$ put $Y(r)=y_{v/\sqrt r}(Q)$
(a log mass in this section) and denote the six values at
$r=1,2,4,8,16,32$ by $R,P,Z,W,V,J$. Thus $P$ here is a scalar,
distinct from the quotient in the leaf routine.

Up to vanishing errors the geometric inequalities used below are
\begin{align}
 0\le \theta&\le\delta-f,\quad x\le2.002\theta,\quad
 J\le .000216+.0862(2.064\theta-x),\label{eq:profiles}\\
 u&\le J+5\theta-1.400x,\quad u\le R\le u+.000001x,\quad
 \theta-x/2\le R-P\le\theta-.49965x .\nonumber
\end{align}
Indeed $J$ gains at most $\eta$ from the terminal quotient $Q_0/G$
by the upper fiber bound. Apply the proof of~\eqref{eq:sfr} to $Q_0,D$
using this $J$. For the last two estimates Poisson summation and
$Q^*\subseteq Q_0^*$ give
\[
 0\le Y(r)-\big(y_{v/\sqrt r}(Q_0)-y_{v/\sqrt r}(D)\big)
 \le y_{\sqrt r/v}(D^*)\le x h(32/(rB_0)).
\]
Here the dual of $D$ has all scales at least
$\sqrt{32}/(\sqrt{B_0}v)$, giving the last step by the stable factor bound.
At $r=1$ the last coefficient is below $.000001$. In the difference
$R-P$, the dual term for $D$ at $r=1$ cancels upon writing the
growth of $D$ by duality. The remaining upper bound is
$\theta-x/2+x h(16/B_0)\le\theta-.49965x$.
For the lower bound note that
\[
 R-P=\theta-x/2+
 \big(y_{\sqrt2/v}(Q_0^*)-y_{1/v}(Q_0^*)\big)
 -\big(y_{\sqrt2/v}(Q^*)-y_{1/v}(Q^*)\big).
\]
The increment on the larger dual dominates by section covariance.
The six values are nonincreasing with successive drops in $[0,k/2]$
which are themselves nonincreasing. They and the other normalized
parameters in~\eqref{eq:profiles} lie in $[0,1]$ by those bounds.
Write $Y^+(r)$ for the linear interpolation between the listed values
in $r$. It bounds $Y(r)$ above by log-sum-exp convexity.

The estimate for $J$ admits a second form without a rank loss.
Apply the final zero-output stretching call on $G/D$ with lengths
measured in units $s=v/\sqrt{32}$. Let $b=\operatorname{rank}U_0/n$
for its comparison prefix, and $C=h(1/K)<2$. In the second
integrated estimate in the proof of Lemma~\ref{lem:stretch}, keep
the initial value of the dual potential. Thus
\[
 (n\ln2)^{-1}\sum\int w\,du
       \le Cb-y_1(U_0^*)+o(1).
\]
In these units the width defining $P$ is $4$. Since $U_0$ is a
section of the projected lattice, Poisson summation gives
$P\ge y_4(U_0)\ge 2b-[\det U_0]$.
Therefore $y_1(U_0^*)\ge\max(0,2b-P)$ by duality at unit width,
and the preceding right hand side is at most $CP/2+o(1)$.
The original estimate for the other potential and the terminal
quotient bound now give
\[
 J\le\eta+(1+1/\lambda)h(K)+
          \frac{\lambda h(1/K)}{2(1-\lambda)}P+o(1)
      \le .000216+.0431P .
\]

\paragraph{Two comparison prefixes.}
At the last, zero-output call on $G/D$ rescale lengths by
$1/s=\sqrt{32}/v$. Track the comparison sections of the stretching
proof for $K_1=4.7$ and $K_2=8.4$ simultaneously. Denote them by
$U_1,U_2$ with initial rank fractions $b_1,b_2$. They stay nested.
Indeed, intersection with a common subspace preserves inclusion.
After it or after a stretch, a section whose largest canonical scale
is at most $\sqrt{K_1}$ lies in the larger lattice's canonical prefix
through $\sqrt{K_2}$. Otherwise its nonzero image in the quotient would
have determinant per dimension at most $\sqrt{K_1}$ by contraction
after quotienting out the kernel, in contradiction to the lower
scale bound there.

Let $C_i'$ denote the covariance in the direction of the stretch for
$AU_i$ and put $H_i=h(K_i)$. Split $c-C_1'$ into $c-C_2'$ and
$C_2'-C_1'$. Applying the first integrated potential estimate to
$U_2$ bounds the former integral by $n(\ln 2)H_2$. For the latter use
$G(AU_2)-G(AU_1)$. The initial quotient has scales above
$\sqrt{K_1}$ and rank $(b_2-b_1)n$. At a restriction the log difference
does not increase, by simultaneous intersection as in the original
argument. Further prefix cuts of $AU_2$ can only reduce the
difference. Cuts of $AU_1$ can increase it by at most
$(\ln 2)H_1$ per discarded dimension, and these have total rank at
most $b_1n$. Since the potential is nonnegative, the latter integral
is at most $n(\ln 2)b_2H_1$. Also
\[
 b_2\le (R-P)/(1/2-h(16/K_2))
\]
by applying centered increment domination to the initial $U_2$
in $Q$.

Keep the initial dual potential in the second integral estimate.
Write $j=y_1((G/D)/s)$ and let $U$ be the initial $U_1$ in rescaled
units. For $(L,Y)=(2,P)$ or $(3/2,Z)$ we have
\[
 y_1(U)\ge j-H_1,\qquad
 Y\ge y_{2^L}(U)\ge Lb_1-[\det U].
\]
The first bound uses the upper fiber estimate on the quotient.
By Poisson summation,
$y_1(U^*)\ge\max\{0,Lb_1-Y+j-H_1\}$.
Thus for $C=h(1/K_1)<L$ the normalized integral of $w$ is bounded by
\[
 Cb_1-y_1(U^*)+o(1)\le (C/L)(Y-j+H_1)+o(1).
\]
Inserting both integral estimates into the stretching proof and
writing $m=\lambda C/((1-\lambda)L)$ gives
\[
 J\le\eta+j\le\eta+
 \frac{(1+1/\lambda)(H_2+b_2H_1)+m(Y+H_1)}{1+m}+o(1).
\]
For $c=.09$ and $\lambda=.06$, outward rounding yields
\[
 J\le .000018+.034411P+.010921(R-P),\qquad
 J\le .000021+.045361Z+.010797(R-P).
\]

\paragraph{Additional secants for the centered mass.}
Put $Y_j=Y(2^j)$ and $d_j=Y_j-Y_{j+1}$ for $0\le j\le4$.
One choice for $Y^+$ uses the usual dyadic secants. A second
choice interpolates at the nine nodes $2^h c'/8$ for
$c'=8,9,\ldots,16$ on each interval $[2^h,2^{h+1}]$,
$0\le h\le4$. Both use $J$ at all arguments above $32$.

Here are the additional upper bounds. For each odd
$m\in\{3,5,7,9,11,13,15\}$, let $j=\lfloor\log_2 m\rfloor$
and $\gamma=\log_2 m-j$. The increment
$D_m(t)=Y(t)-Y(mt)$ is nonincreasing by the centered increment
argument applied to four copies. Indeed an integral quaternion of
norm squared $m$ exists by the four-square theorem, and the matrix of
left multiplication has transpose times itself equal to $mI$.
We claim that
\[
 D_m(t)\ge\sum_{a=1}^j D_2(2^at)+\gamma D_2(2^{j+1}t).
\]
Set $e_i=\lfloor i\log_2 m\rfloor$ and $t_i=m^it/2^{e_i}\in[t,2t)$.
Sum $D_m(t)\ge D_m(t_i)$ from $i=0$ to $N-1$. The sum on the right
is $Y(t)-Y(t_N)\ge0$ plus $e_{i+1}-e_i$ dyadic drops for each
$i$, starting at $t_{i+1}$ and doubling the argument each time.
Every group has $j$ drops bounded below by the corresponding
terms in the displayed sum, and $e_N-jN$ groups have one more.
Divide by $N$ and take the limit.

At a nondyadic node, write $c'/8=m/2^j$ with $m$ odd.
Put $e=\min(h,3)$ and $a=\max(e-j,0)$. Apply the claim at
$t=2^a$, then rescale to the desired node. The resulting bound is
\[
 Y(2^hc'/8)
 \le Y_a-(Y_{a+1}-Y_{a+j+1})-\gamma d_{a+j+1}
    +\mathbf1_{e<j}(Y_e-Y_j)-\mathbf1_{h=4}d_4 .
\]
Indeed when $e<j$ the successive halvings add at most
$d_{j-1},\ldots,d_e$. For $h=4$ the final doubling subtracts
at least $d_4$. Rounding $\gamma$ down is safe. At the two
dyadic nodes use their actual values. Convexity of $Y$ validates
the linear interpolants, including when a new bound is weaker
than a dyadic secant.

\subsection{From shifted mass to a window}
Let $t_Q$ denote the projected target and set
$\kappa=\pi/(nv^2\ln2)$. Write $d$ for the original optimum distance,
$d_Q$ for the projected one, and $d_p$ for the minimum distance
of a lift of label $p\in Q$ to the original target. Define
\[
 e_p=\kappa(d_p^2-d^2),\quad
 h_p=\kappa(\|p-t_Q\|^2-d_Q^2),\quad
 g_*=\kappa(d^2-d_Q^2).
\]
We have $e_p=h_p+f_p-g_*$, where the normalized best squared fiber
residual $f_p$ and $g_*$ are in $[0,A]$. Put
\[
 H(r)=\left[\sum_p2^{-nr e_p}\right],\qquad
 B(r)=\left[\sum_p2^{-nr h_p}\right],\qquad
 b(r)=k-B(r)+r(A-g_*).
\]
Thus $k-H(r)\le b(r)$. At $r=1$, summing over the section $D$ by
centered maximality and comparing minimum distances gives
$B(1)+g_*\ge[Z_v(Q_0,t_0)]-y_v(D)$. In fact the minimum in $Q_0$
is no greater than $d$. Consequently
\[
 b(1)\le \ell_1=\delta+\theta-a-u+A .
\]
Here we used~\eqref{eq:fail} at the actual expensive width.

For each doubling use $\ell_{2r}=2\ell_r+Y^+(2r)$.
More generally for $1\le t\le2$ use
$\ell_{tr}=t\ell_r+(t-1)Y^+(tr)$ from the nearest lower dyadic $r$.
These are upper bounds for $b$ since convexity on $[tr/2,tr]$
and the one-shift midpoint inequality give
\[
 tB(r)\le 2(t-1)B(tr/2)+(2-t)B(tr)
       \le B(tr)+(t-1)(k+Y(tr)).
\]
For a selected precision $q$ and an exponent $\alpha\in\{0,.0949\}$ put
\[
 \lambda=\max(\delta-\alpha a,\ell_q),\qquad
 E^+=\ell_q+Y^+(q)+qA,\qquad K=k-\lambda .
\]
The following counts are analytic, so real powers pose no computational
issue. Above $p\in Q$ count classes of lifts modulo $2F$. Let $M_p(s)$ be
the number of classes containing some $v'\in L$ above $p$ with
$q\kappa(\|v'-t\|^2-d^2)\le s$. Define
\[
 N(s)=\sum_{p:M_p(s)>0} M_p(s)^\alpha,\qquad
 N_0(s)=|\{p:q e_p\le s\}|.
\]
Thus $N_0\le N\le 2^{\alpha an} N_0$. Take the first crossing $E_0$
with $[N(E_0)]\ge K+E_0$, decreasing $K$ by $n^{-1/3}$ in this
definition and until the end of the window analysis. Then
$E_0\le E^++o(1)$. Indeed
$2H(q/2)\le k+Y(q)+H(q)+qA$ by comparison to $B$ and the one-target
bound. The mass in $H(q)$ past $E^++n^{-1/3}$ is at most
$2^{n(H(q)-n^{-1/3}/2)}$. Integrating
$n\ln2\, N_0(s)2^{-ns}$ up to this cutoff, with the endpoint term
$N_0(s)2^{-ns}$ there, gives a crossing for $N_0$ since
$H(q)\ge k-\ell_q$. This also proves the assertion for $N$.
The same reasoning with the ordinary dyadic interpolant bounds
$E_0/q$ even when the algorithm uses another table, provided the
tail cutoff uses the ordinary upper bound for $b(q)$ and the
crossing uses $H(q)\ge k-\ell_q$. In particular
\[
 E_0/q\le\delta+\theta-a+2A+R-u+o(1)<.191,
\]
since the ordinary recursion has $\ell_q/q\le\ell_1+(1-1/q)R$.
All endpoints and logarithmic counts used below are bounded.

\paragraph{A second window.}
Define
\[
 D_*=\min_{0\le s\le E_0}\max\{s,\ K+2s-[N(s)]\}.
\]
There are only finitely many jumps and all counts include ties,
so take a minimizer $s_*$. Then $s_*\le D_*\le E_0$ by evaluating
at $E_0$, and $[N(s_*)]\ge K-D_*+2s_*$. We have
\[
 [N(s)]\le K+s,\qquad [N(s)]\le K-D_*+2s\quad (0\le s<E_0).
\]
For the latter use the minimum when $s<D_*$ and the first bound
otherwise. Thus we can use either of the following windows.
\[
\begin{array}{c|cccc}
 &\widehat q & E & L & D_{\rm w}\\ \hline
 0&q&E_0&\lambda&D_*\\
 1&2q&2s_*&\lambda+D_*&0
\end{array}
\]
For the rest of this section write $p_0=\widehat q$, $K'=k-L$,
and use $p_0$ in the definitions of $M_p,N$. With the vanishing
adjustment in $K'$ understood, both windows satisfy
\begin{equation}\label{eq:cross}
 m:=[N(E)]\ge K'+E,\quad D_{\rm w}\le E,\qquad
 [N(s)]\le K'+\min\{s,2s-D_{\rm w}\}\quad(0\le s<E).
\end{equation}
For the second window the interior bound follows by rescaling the
second inequality for the first. The endpoint can have a large tie.

\subsection{Trial counts from parity collisions}
Fix $z$, the projection of one optimum in $L$. Bin labels in the
window by the dyadic size of $M_p(E)$. Some bin with
$M_p(E)=2^{\mu n+O(1)}$ carries an inverse polynomial fraction of
$N(E)$ and therefore has $2^{(m-\alpha\mu)n+o(n)}$ labels. Here
$0\le\mu\le a$. Group the parities $z-p\bmod 2Q$ by the dyadic
multiplicity of these labels. Some bin with $2^{(k-\tau)n}$
parities of multiplicity $2^{pn+O(1)}$ contains a polynomial
fraction. In rate formulas $p$ now denotes this multiplicity rate.
In particular
\begin{equation}\label{eq:p}
 p=m-\alpha\mu+\tau-k+o(1),\qquad
 p+\alpha\mu\ge E+\tau-L-o(1).
\end{equation}

For $1\le t'\le2$ write $t_1=t'p_0$ and let $C$ count ordered pairs
of labels of the first bin in the same projected parity. We claim
\begin{align}
 [C]&\le 2m-K'+\mathcal C(t_1)
        -(2-t')E-(t'-1)D_{\rm w}+o(1),\label{eq:collision}\\
 \mathcal C(t_1)&=Y^+(t_1)+
 \min\left\{t_1 A,\ a,\ \tfrac a2\log_2(1+t_1/8)+.156x+8\eta\right\}.
 \nonumber
\end{align}
To see the first choice, write $b'=(p_1+p_2)/2$,
$h=(p_1-p_2)/2$ for the projected midpoint and half-difference.
With $c_h=p_0\kappa\|h\|^2$ we have
$p_0 e_{b'}+c_h\le E+p_0 A$ by the parallelogram law and the
fiber bound. For $c_h\le p_0 A$ there are at most $2^{nm}$ pairs
per $h$ and at most $2^{n(Y(t_1)+t_1 A)}$ choices of $h$.
Use $m\ge K'+E$ and $D_{\rm w}\le E$. For larger differences
the number at fixed $h$ is at most $N(E+p_0A-c_h)$, interpreted as
zero at a negative argument. The interior estimates in~\eqref{eq:cross}
interpolate to $[N(s)]\le K'-(t'-1)D_{\rm w}+t's$.
Sum the Gaussian over $h$ and use $2m\ge2K'+2E$.

For the second choice take one best full lift per projected label.
A projected parity splits into at most $2^{an}$ full parities, so
Cauchy--Schwarz bounds the projected count by $2^{an}$ times the
full collision count. For full collisions the same estimate applies
with zero fiber error since the full midpoint is a lattice point.

\paragraph{A Fourier estimate.}
For the third choice let $w'^2=v^2/8$, $s'^{-2}=t_1/v^2+w'^{-2}$.
On $F/2F$ put
\[
 A_\sigma=\kappa\dist(\sigma/2,F)^2,\qquad
 \phi(\sigma)=\rho_{s'}(F+\sigma/2)/Y_{w'}(F)
       \le 2^{-nt_1 A_\sigma}.
\]
The bound splits the Gaussian and maximizes the remaining mass at
zero. Poisson summation gives nonnegative Fourier coefficients.
The mean is $\bar\phi=2^{-an}Y_{2s'}(F)/Y_{w'}(F)$, whence
\[
 -[\bar\phi]\le\tfrac a2\log_2(1+t_1/8)+y_{1/w'}(F^*)
 \le\tfrac a2\log_2(1+t_1/8)+.156x+8\eta .
\]
The dual has section $D^*$ and quotient $F_0^*$. Their bounds are
$x h(4/B_0)$ and $8\eta$ by the stable factors and the radius bound.
Within each projected parity the chosen lifts have full parities in
a translate of $F/2F$. Weight each ordered pair by $\phi(\sigma)$
at their parity difference. The total is at least $\bar\phi C$ by
keeping the trivial character, since each character contributes a
squared absolute sum. Add either sign of a shortest representative
of $F+\sigma/2$ to the full midpoint to obtain a lattice point.
The better sign gives $p_0 e_{b'}+c_h\le E+p_0 A_\sigma$.
Group $A_\sigma$ into intervals of width $1/n$ with upper endpoints
$A'$. In each interval repeat the first count with $A'$ replacing
$A$. At fixed $h$ the map to $b'$ remains injective across all
differences in the interval. The weight cancels the loss $t_1 A'$
up to $O(1/n)$. Sum over the intervals and divide by $\bar\phi$.

\paragraph{Using all lift classes for the full-parity estimate.}
There is a saving in the second choice of the collision bound.
Here put $D$ equal to the number of ordered collisions of full
lifts after choosing one allowed lift per class of each projected
label in the bin. Within each projected parity the lifts split
into at most $2^{an}$ full parities, so Cauchy--Schwarz gives
$D\ge 2^{(2\mu-a)n-O(1)} C$. On the other hand, for fixed projected
labels in that parity there are at most $2^{\mu n+O(1)}$ full
collisions. Indeed, each class for the first label forces the class
of the second label. If such a collision exists then the same
midpoint argument holds with zero fiber error. Thus the preceding
midpoint count bounds $[D]$ with zero charge and an additional
$\mu+o(1)$. Consequently $a$ may be replaced by $a-\mu$ in the
full-parity option.
Writing $G$ for any of the three fiber charges in~\eqref{eq:collision},
the resulting charge in the trial exponent is bounded by
\[
 2\alpha\mu+\min\{G,a-\mu\}
 \le (1-2\alpha)G+2\alpha a
\]
since $0\le2\alpha\le1$.

For the remainder of the proof write $\mathcal C_\alpha(t_1)$
for $Y^+(t_1)$ plus $(1-2\alpha)$ times the minimum fiber charge in
\eqref{eq:collision}. Any single one of the three upper bounds can
also be used.
Finally $[C]\ge k-\tau+2p-o(1)$ by the multiplicity bin. Hence
\begin{equation}\label{eq:T}
 \tau\le L+2\alpha a+\mathcal C_\alpha(t'p_0)
       -(2-t')E-(t'-1)D_{\rm w}+o(1).
\end{equation}
The two terms with $\alpha$ in this analysis serve different roles.
The trial bound trades a smaller set of projected labels against a stronger full-parity estimate.
The inspection bound below will use the additional choices of full
parity over each of those labels.

\subsection{Two lists and an exact ordering}
For a uniform parity $c'\in Q/2Q$ use lists on $Q+c'/2$ at centers
$t_Q$ and $0$. The intended pair for a label $p'$ in the chosen
bin is
\[
             x'=(z+p')/2,\qquad y'=(z-p')/2 .
\]
The two belong to the same half-coset when $c'=z-p'\bmod 2Q$.
Let $d_X,d_Y$ be the two individual distances in that half-coset.
The squared distances of any two children sum to at least $d_Q^2$
by the parallelogram law. For the intended pair the sum is at most
$d_Q^2+(E/p_0+2A)/(2\kappa)$. For the list width $w\in[v/\sqrt8,v]$
put $b=v^2/(2w^2)\in[1/2,4]$. Thus the child tolerances $u_X,u_Y$ in
width-$w$ units can be chosen to satisfy
\begin{equation}\label{eq:eligible}
 u_X+u_Y+2b\kappa(d_X^2+d_Y^2-d_Q^2)
  \le b(E/p_0+2A)+o(1)=U_b+o(1).
\end{equation}
The right side is fixed before sampling the parities.
Within a successful parity, bin the actual two excesses on a grid of
mesh $1/n$ and round up. One bin retains a polynomial fraction of
the witnesses. Run all guesses for the two tolerances. An ineligible
guess is skipped after finding $d_X,d_Y$. Use an upper guess for
$d_Q^2$ within $v^2$, from the same projected baseline grid as before,
and an upper guess for $E$ to within $1/n$. This adds only $O(1/n)$
to the displayed test. A single correct global guess for these last
two parameters works for all parities.

\paragraph{Spending the multiplicity.}
The total filter budget is $p+\alpha\mu$. The first $p$ bits per
dimension act on projected labels. The remaining $\alpha\mu$ bits
per dimension act on full parities within each label. Try all integer
splits of each budget between the two children, rounded to within
$O(\log n)$ bits of the bin estimates. In particular every split
of the total between the two sides can be realized.

For every split use independent affine restrictions on the two
root labels in integer coordinates after translating the half-coset.
Fix a polynomial $l$ large enough that all relevant integer
coordinates have absolute value below $2^l$. With $j$ bits take a uniform
affine row $h$ modulo $2^{l+j+2}$, retaining a label $v'$ when
$h(v')<2^{l+2}$ in least nonnegative residues. A fixed label survives
with probability $2^{-j}$. For distinct labels $v',w'$ the two
survival events are independent. Indeed conditional on $h(v')$ the
linear part is uniform, so $h(w')-h(v')$ is uniform on the multiples
of $2^g$, with $g$ the minimum two-adic valuation of the nonzero
coordinate differences. Since $g\le l+1$, every translate of the
tested interval contains the same number of these multiples.

At the root join, in common parity $r'$, write the two inputs as
$r'+2v'$ and $r'+2w'$. The midpoint is $r'+v'+w'$. Sorting the
first list by the linear row value lets us report the required
circular interval for each second-list entry in polynomial time
plus polynomial time per reported pair. These operations are on
integer labels after translating the target into the chart of $Q$.

For the extra bits on each side choose a uniform binary matrix on
the coordinates of $F/2F$, with as many rows as the bit count.
Use independent matrices for the two sides. With coordinates for the
full parities above $c'$ chosen in a single affine chart, test for a
uniform row image, freshly chosen for each retained projected child
label. The linear part can be shared across all queries in one
repetition, allowing common table preprocessing. For two distinct
full parities of a given label the tests are pairwise independent.
For distinct projected labels independence follows from the offsets,
even conditional on the matrices. Bits in both filters are independent
of the tree. Root occurrences with a common projected label are
deduplicated before lifting.

In addition mark each potential heap entry independently with
probability $2^{-(1-\alpha)\mu n}$ up to a factor two. A mark
requests an exact computation in $F$ for the sum when the entry
is inspected. The marks can be generated lazily. Different marks
are used for different splits, repetitions and trials. Only a
marked entry can initiate this computation. Cache it by projected
sum. A more conservative bound caches only by the ordered projected
pair within a single repetition.

\paragraph{Why a hit survives.}
For a successful projected parity and a fixed tolerance bin there
are $2^{pn}$ projected witnesses up to polynomial factors. Each
has $2^{\mu n}$ lifts up to polynomial factors, with distinct full
parities relative to the fixed best lift of $z$. The next lemma uses
one additional bin of polynomial index. For a fixed split, consider
the number of witnesses whose projected filters, full-parity filters
and mark all succeed. Its expectation is between inverse polynomial
and polynomial, since the total exponent spent is $p+\mu$.
For witnesses of different projected pairs all the events in this
product are pairwise independent across the two witnesses, since
both projected child labels differ. Within a projected pair only
the projected filters are shared. Its off-diagonal contribution,
summed over the pairs, is at most a polynomial times
\[
 2^{n(p+2\mu)}2^{-n(p+2\alpha\mu+2(1-\alpha)\mu)}=1 .
\]
Thus Cauchy--Schwarz gives inverse polynomial success probability.
Repeat independently enough times for simultaneous success for
every split with failure at most $e^{-n^2}$. Precompute the polynomially
many independent matrix versions once before the shifts. For each
fixed trial the above repetitions are independent. A union bound
suffices across trials, without independence between trials in the
matrix choices. The probability of sampling a designated parity
itself uses independent shifts. Keep repetitions as separate pairs
of lists. Independently amplify tree coverage of every needed label.

\paragraph{All full lifts per child.}
For a fixed child label and full parity above $c'$, the best lift is
a nearest point in a translate of $F$. All $2^{an}$ such problems
for one label can be solved together in $3^{an}2^{o(n)}\poly(B)$
time after shared preprocessing. Indeed after a fixed translation
they are the cosets of $F$ in $F/2$. Let $\mathcal V$ be the Voronoi
cell of $F$. Precompute one shortest representative in each class
of $(F/2)/(3F/2)$ by exact CVP, at rate $(1+\log_2 3)a$.
Reduce the query by a closest vector of $F/2$, costing rate $a$,
and keep track of the permutation of the cosets. The reduced target
$r$ belongs to $\mathcal V/2$. If it is interior, any closest point
of any requested coset lies in $r+\mathcal V\subset
\operatorname{int}(3\mathcal V/2)$. It is therefore the unique
shortest representative of its class in the table. On the boundary
take the limit of $(1-\epsilon)r$ as $\epsilon$ decreases to zero.
Both the minimum over the finite table in each class modulo $F$ and
the true distance are continuous. One table scan thus suffices.

Group the ordinary table by the image of the extra binary rows,
translating the offset when the query reduction permutes the parities.
For the identity of a winning point use a deterministic tie rule.
An empty query bucket requires only polynomial work in addition to
its reduction.

\begin{lemma}[Short lift tables]\label{lem:shorttable}
Suppose the geometric moment constant is $.09$, $B_0=3.47$, $A=.1327x+\eta$,
$0\le\alpha\le .0949$, and $b\le4$. With shared setup of rate
$(3+\log_2 3)a$, both root estimates may charge
$2A-\Gamma$ in place of $2A$, where $\Gamma=.1273x-\eta$.
This holds with up to $\alpha\mu n$ additional full-parity filter
bits assigned to either side.
\end{lemma}
\begin{proof}
For the intended parent lifts let $\omega$ be the sum of their
normalized squared fiber residuals. Write
$d'=A-g_*\ge0$ and $T'=2d'+\omega$. Guess $d'$ within $1/n$ globally and bin $T'$ within $1/n$
among the successful lift classes, retaining a polynomial fraction
at each of the class, label and parity selections by pigeonholing.
More explicitly, pick a most frequent bin within each label, then
within each projected parity, then among those parities. The same
bin now works on a polynomial fraction of the parities with a
polynomial fraction of labels in each. We may choose the tolerance
bin inside each trial after this selection. Redefine $\tau$ by
the number of remaining parities. The change is $O(\log n/n)$,
absorbed by all the rate estimates.
In particular each retained projected witness still has
$2^{\mu n-o(n)}$ classes in this bin. For a selected lift let $f'_p$ denote its normalized
squared fiber residual, so $h_p+f'_p-g_*\le E/p_0$. With
$h_z+f_z=g_*$ we obtain $h_z+h_p\le E/p_0+2g_*-\omega$.
Thus the parallelogram law allows $2A-T'$ in the eligibility test. If $T'\ge\Gamma$,
the ordinary table suffices. Otherwise each intended child has
normalized squared fiber residual at most $\omega/2$, and the
nearest lift in its full parity satisfies the same bound.

Write $\mathcal V$ for the Voronoi cell of $F$. For each of
polynomially many independent offsets $o_i$ modulo $F/8$,
tabulate one shortest representative per class modulo $3F/2$
for every translate $F/2-o_i+t'$ with $t'\in(F/8)/(F/2)$.
There are $4^{an}$ translates and $3^{an}$ entries each, obtained
by CVP of rate $a$ per entry. Group by the image of the full-parity
filter and sort within each group by norm. For a query center $r$
let $a_i$ be a nearest point of $o_i+F/8$ and put $u_i=a_i-r$.
This reduction determines the translate and the change of offset
in the parity test. Every nearest residual $v'$ in a requested
parity lies in $\mathcal V$. Hence $v'-u_i\in9\mathcal V/8$
is the unique shortest representative of its class modulo $3F/2$
and occurs in the corresponding table.

First take $o_i$ uniform on the torus. Then $u_i$ is uniform on
$\mathcal V/8$. Successive rounding of a uniform class first in
the canonical factors of $D$ and then in $F_0$ gives
\[
 \mathbb E\,\kappa\|u_i\|^2
 \le ( .1327 x/3+\eta )/64 .
\]
Indeed each projected class is uniform conditional on earlier
roundings, and the moment bound on a stable factor uses $.09$ in
place of the radius coefficient $.27$. For any fixed $r,v'$,
Markov's inequality and central symmetry give probability at
least $.001/(2\cdot1.001)$ of both
$\langle v',u_i\rangle\ge0$ and squared norm at most $1.001$
times the displayed bound in normalized units.

Use dyadic offsets in a basis parallelepiped, coupling them to
uniform offsets by rounding the coefficients down. Polynomially
many bits suffice to make the error lie in $2^{-n}\mathcal V/8$,
using basis length bounds and an inverse basis norm bound on
the inradius. Outside a set of probability at most
$1-(1-2^{-n})^{an}$ the continuous residual belongs to
$(1-2^{-n})\mathcal V/8$ in its interior, so the same lattice
index remains closest and the change in normalized squared norms
is $O(2^{-n})$. Thus for sufficiently large $n$ each offset gives
probability at least $1/3000$ of
\[
 \kappa\|2(v'-u_i)\|^2\le
      2\omega+1.001(.1327x/3+\eta)/16+o(1)
\]
for each needed $v'$. The allowance can be taken inverse polynomial.
Take $10^4(P+n^2)$ offsets, where $P$ bounds the total encoding
length of a query and a nearest residual before offset reduction.
Such a polynomial follows from the coordinate caps and the bound
$\|v'\|\le\mu(F)$. A union bound over the at most $2^{P+1}$
possibilities suffices even for adaptive queries. Scan this prefix
for every offset and keep the best actual lift found per parity.
All reductions together cost rate $a$.

Write $\beta v^2$ for the squared canonical scales of $D$,
using $\sum_\beta$ for the sum with multiplicity divided by $n$.
Since $1.22<.27\pi/\ln2<1.22374$ and $1.22374 B_0/32<.1327$,
successive rounding gives
$d'\ge1.22\sum_\beta(.1084-\beta)_+$.
Project away $F_0$ and the factors with $\beta<.044$, allowing
three classes per discarded dimension for the doubled entries
modulo $3F$. On the rest use Gaussian maximality at squared width
$.365v^2$. The charge per dimension of $D$ before the radius term
is at most
\[
             .8789+11.1(.1084-\beta)_+ .
\]
Indeed this dominates $\log_2 3$ on discarded factors and
$h(\beta/.365)$ on the rest, by convexity on $[.044,.1084]$,
monotonicity and $h(.044/.365)<1.530$, $h(.1084/.365)<.8789$.
Thus the unfiltered prefix rate is at most
\begin{multline*}
 (\log_2 3)f+.8789x+11.1d'/1.22+
     (2T'-4d'+1.001(.1327x/3+\eta)/16)/.365\\
 \le (\log_2 3)a-4(\Gamma-T')+o(1).
\end{multline*}
Here $.8789+(2\cdot.1273+1.001\cdot.1327/48)/.365<1.5849$.
The function $h(t)$ is convex here by differentiating twice,
since $4\pi(.09)t<1$ on this interval. Uniform filter offsets give the
extra bit saving on this prefix.

To include the reduction cost we need
$4(\Gamma-T')+\alpha\mu\le(\log_2 3-1)a+o(1)$.
For $T'\ge.0049x$ the left side is at most $.4896x+.0949a$.
Otherwise $d'<.00245x$ and $\omega<.0049x$. The factors
$\beta<.06$ have total rank fraction at most
$.00245x/(1.22\cdot.048)<.042x$. Project away these factors
and $F_0$, allowing two lift classes per discarded dimension.
All retained witness classes have normalized squared fiber residual
at most $\omega+o(1)$. Gaussian maximality at squared width $.06v^2$
therefore gives
$\mu\le f+.042x+h(1)x+.0049x/.06+o(1)\le f+.33x+o(1)$.
This proves the required inequality in the remaining case.
The saving $4(\Gamma-T')$ on each side covers the change from
$2A-T'$ to $2A-\Gamma$ in both root estimates.
\qed\end{proof}

\paragraph{Exact inspection and repair.}
For each retained full parity $b'$ above $c'$ use the best available
child lifts $\widehat x,\widehat y$ in $L+b'/2$ at centers $t,0$.
The additive key is
\[
   2(\|\widehat x-t\|^2+\|\widehat y\|^2)
  =\|\widehat x+\widehat y-t\|^2+\|\widehat x-\widehat y-t\|^2 .
\]
The right side comes from two full lattice points. Any selected lift
of a witness partner and the fixed optimal lift of $z$ yield full
children in the corresponding parity by half-sum and half-difference.
For a surviving witness, minimizing each child there can only lower
the key. The short table keeps these minima. The resulting sum projects
to $z$, but need not itself be optimal. A mark guarantees the
exact lift computation on that sum, which recovers an optimum.

Sort the second list by its key contribution within each full parity.
Initialize one heap row per first label and retained full parity with a
nonempty second list. Merge the rows from all trials and repetitions
by increasing key, advancing the row after each pop. Check every
genuine sum and perform the marked repairs. The heap operations take
polynomial bit cost per pop with random access. If $E=0$, a hit
guarantees that the first key is $2d^2$ and both parents are optimal,
so this case needs only one pop in the analysis.

For $E>0$ charge all entries through $2d^2+E/(p_0\kappa)$, including
ties. For a fixed projected pair of parents $(p_1,p_2)$ the two
projected child labels, as well as their projected parity, are
uniquely determined. Suppose the parent excesses in units of $p_0$
are bounded by $s_1,s_2$. Put $B'=M_{p_1}(s_1)M_{p_2}(s_2)$.
At most $\min(2^{an},B')$ full parities can contribute. Indeed the two
parent classes modulo $2F$ determine the child parity modulo $L$.
Take the potential entry for each parity before applying filters.
It is fixed by the two unfiltered lift computations, since tabulation
uses only a parity test followed by an independent minimum for
each parity. Use a fixed rule for ties. Conditional on retaining the
projected labels, the two full-parity filters give expected pop count
at most
\[
  2^{-\alpha\mu n+o(n)}\min(2^{an},B')
 \le 2^{((1-\alpha)a-\alpha\mu)n+o(n)}(B')^\alpha .
\]
The probability of at least one requested repair for this projected
pair is at most
\[
 \min\{1,2^{-\mu n+o(n)}B'\}
       \le 2^{-\alpha\mu n+o(n)}(B')^\alpha
\]
for $B'>0$. This uses the marks and the union bound. The repair
cost has rate at most $(1-\alpha)a$ in the reference calculation.
We justify the actual recursive rate below.

Sum $(B')^\alpha$ over the projected pairs at this key cutoff.
An endpoint excess $E$ forces the other to equal zero, giving at
most $2N(E)N(0)$. For the interior use bins of width $1/n$ capped
strictly below $E$, taking the left limit at $E$ for the final bin.
The upper endpoints sum to at most $E+2/n$. By~\eqref{eq:cross}
the total has rate at most $\max(m+K',2K'+E)=m+K'$.
Count every split and repetition for this upper bound. The probability
of the required projected parity per trial is $2^{-kn}$ and the
projected filters cost $p$. With $\lceil n^2 2^{\tau n}\rceil$
trials up to a factor two, the expected rate is at most
\begin{equation}\label{eq:scan}
 \tau-k-p+(1-\alpha)a-\alpha\mu+m+K'
       =1-L-\alpha a+o(1)\le1-\delta+o(1).
\end{equation}
This is an unconditional bound. The algorithm runs until the cap or
exhaustion and never needs to recognize the witness key.

\section{Paying for both lists}\label{sec:budget}
A setting specifies $q$, an interval $[\beta,r]$ for $b$ with
$1/2\le\beta<r\le4$ and $r/2\le\beta$, the secant table and
$\alpha$. We use $1\le q\le 16$, $r\le2q$. The only interval
starting below one is $[1/2,1]$. The full list of rational settings
is in \texttt{verify-cvp-v3.py}. For each, the algorithm tries both
windows in Section~\ref{sec:window}. Use $p_0,E,L,D_{\rm w}$ for
one of them and let $T$ denote the upper bound in~\eqref{eq:T} with
$t'=2$. In the certificate the charge in $\mathcal C_\alpha(t_1)$, before multiplication by $1-2\alpha$, is
$t_1 A$ for $t_1\le2$, the Fourier bound for $2<t_1\le18$ and $a$
thereafter. All inequalities labelled as rates suppress $o(1)$.

\subsection{Filter split and lifted root costs}
For a fixed trial geometry let $X,Y$ denote unfiltered expected
root counts for the two children in the lower Poisson model.
They are the normalized masses multiplied by $2^{nu_X},2^{nu_Y}$.
The algorithm interleaves all splits and uses a complete pair of
lists from a first finishing split, including its lifts and all its
repetitions. For analysis set $X=Y=0$ on ineligible trials after
the preliminary distance tests. Those tests are charged separately.

Put $p_{\rm all}=p+\alpha\mu$. The best split bounds expected work
at the roots, after removing the common table cost per label, by
a polynomial factor times
\[
 2^{-np_{\rm all}}(X+Y)+2^{-np_{\rm all}/2}\sqrt{XY}.
\]
Indeed equate the discounted sizes, clip the split and round to whole
bits. Distribute the projected bits and extra bits to realize the
chosen split. The short table lemma pays for the reductions and
reading the root labels even though only projected bits reduce
the number of such labels. The interleaving costs a polynomial
factor and success holds simultaneously for the splits.

Write $S(b)=\sum_{j\ge1}2^{-j}Y(2^j b)$, with $Y(\cdot)$ the
centered profile. By iterating the ternary and binary terms of
\eqref{eq:parities}, respectively, for either fixed child center $b_0$
we get
\[
 [\E\,Z_w(Q+c'/2,b_0)]\le ck+S(b),\qquad B(b)\le k+S(b).
\]
Here $B(b)$ uses width $\sqrt2 w$. In each iteration the centered
terms are $Y(2b)/2,Y(4b)/4,\ldots$ and the remaining normalized
term tends to zero after discounting. For $S^+(b)$ use the chosen
upper table termwise and bound the whole tail from argument $32$
onwards by its weight times $J$.

For a witness bin with parameter $T'$ from Lemma~\ref{lem:shorttable},
set $T_0'=\min(T',\Gamma)$ and $U'=b(E/p_0+2A-T_0')$.
Enforce eligibility with this bound, with inverse polynomial slack.
When $T'\ge\Gamma$ use the ordinary table and otherwise the
short one. If $\Gamma<0$ the ordinary bound suffices.
Put $\sigma=4(\Gamma-T_0')$. Both table costs admit the discount
$\sigma$, and $U'-\sigma\le b(E/p_0+2A-\Gamma)$. The contribution
from the sum term therefore has rate at most
\[
 \tau+(\log_2 3)a-\sigma+ck+S(b)+U'-p_{\rm all}
 \le .584963+a+S(b)+L+b(2A-\Gamma)+(b/p_0-1)E .
\]
For the product term the map to the sum and difference is bijective
across half-cosets. Thus
\[
 \E_{c'}[\rho_w(Q+c'/2-t_Q)\rho_w(Q+c'/2)]
       =2^{-kn}\rho_{\sqrt2 w}(Q-t_Q)^2.
\]
The two minima cancel against the eligibility bound giving
$[\E XY]\le U'+2B(b)-k$. By Cauchy--Schwarz the rate including trials
is at most
\[
 \tau+(\log_2 3)a-\sigma+
 \tfrac12(U'+k+2S(b)-p_{\rm all})
 \le .5+1.085a+S(b)+\tfrac12(T+L+b(2A-\Gamma)+(b/p_0-1)E).
\]
In each case use~\eqref{eq:p}. The right sides are convex in $b$.
At both endpoints use $S^+(b)$ and replace $b(2A-\Gamma)+(b/p_0-1)E$
by the corresponding expression below, with $z_+=\max(z,0)$ and
$z_-=\min(z,0)$.
\[
 \begin{array}{cl}
 0& b(2A-\Gamma)+(b/q-1)_+E^++(b/q-1)_-D_* ,\\
 1& b(2A-\Gamma).
 \end{array}
\]
Indeed $D_*\le E_0\le E^++o(1)$ and $b\le 2q$.
This proves the two root estimates.

\subsection{Internal levels}
The internal rates $C_i$ below precede the trial cost. Use the
common tolerance bound $U_b=b(E/p_0+2A)$, valid before any
strengthening of eligibility. Replace the tolerance by this common
bound and average over all half-cosets, including ineligible ones.
The iterated ternary bound in~\eqref{eq:parities} and the binary bound
give, respectively,
\begin{align*}
 D'_i&\le ck+\tfrac12\Delta_i-\sum_{t\ge1}2^{-1-t}\Delta_{i-t},\\
 2 C_i&\le k+C_{i-1}-\Delta_{i-1}+o(1)\qquad(i\ge2).
\end{align*}
Indeed $2(D'_i-ck)\le D'_{i-1}-ck+\Delta_i-\Delta_{i-1}$.
The second inequality uses that the initial term
in~\eqref{eq:ci} at least halves at each step from level one.

\paragraph{Shortening the interval of phases.}
Write $[\beta,r]$ for the allowed interval of $b$, where
$r/2\le\beta<r$. For this argument first use the actual window
parameters and the common tolerance bound
$U_b=b(E/p_0+2A)$. All list rates below are before
paying for trials. Split $[\beta,r]$ at $1$ and $2$ and let
$I_j=[\beta,r]\cap[2^{j-1},2^j]$ for $j=0,1,2$.
Ignore degenerate pieces, since their endpoints are already covered.
Define
\[
 B_l=\sum_{a=l}^4 2^{l-a} d_a,\qquad
 G_{i,j}(b)=2^{-i}\left(U_b+
 \begin{cases}
 Y(8b)&i=1,\\
 V&i\ge2,\ j=0,\\
 J&i\ge2,\ j\ge1 .
 \end{cases}\right)
\]
For $i\le j+2$ the subtracted increments in the iterated ternary
estimate contribute at least $B_{j+2-i}/4$. Indeed
$\Delta_{i-t}\ge d_{j+1-i+t}$ for each $t\ge1$ with the subscript
in range. For every $i\ge j+2$ keep the same lower bound $B_0/4$
as at $i=j+2$, using monotonicity. The initial term is bounded
by $G_{i,j}(b)$, since $y_{-2}=Y(8b)$ and $y_{-4}=Y(32b)$.

Put $\gamma_0=.77$. Test the following direct upper bounds at both
endpoints of each indicated interval, replacing $Y$ by $Y^+$ at
the endpoints only. These tests use convexity of $Y$, linearity of
$U_b$ and convexity of $-\log b$.
\begin{align*}
 i\le j,\ b\in I_j:\quad&
 ck+d_{j-i}/2+G_{i,j}(b)-B_{j+2-i}/4,\\
 i=j+1,\ b\in I_j,\ b\ge2^j\gamma_0:\quad&
 ck+d_0/2+(k/4)\log_2(2^j/b)+G_{i,j}(b)-B_1/4 .
\end{align*}
The first uses $\Delta_i\le d_{j-i}$. For the second,
$\Delta_{j+1}=Y(b/2^j)-Y(2b/2^j)$, where the second term is
at least $P$ and the first is at most $R+(k/2)\log_2(2^j/b)$.

For the levels still to be bounded, let $M$ be the maximum of
\begin{align*}
 &G_{j+1,j}(b)-B_1/4
     &&\text{at both endpoints of } I_j\cap\{b\le 2^j\gamma_0\},\\
 &G_{j+2,j}(\max I_j)-B_0/4
     &&\text{for each nonempty piece } I_j .
\end{align*}
Use $Y^+$ at endpoints as before. The second row bounds the
initial term minus the retained subtractions at every $i\ge j+2$
because the initial term is nonnegative and halves at each step.
In particular $C_i\le ck+\Delta_i/2+M+o(1)$ at all remaining levels.

Put $l=\log_2(2\beta/r)$ and
\[
 H=\frac{1+2c}{3}k+\frac{kl}6+\frac{2M}3,\qquad a_*=k-H .
\]
The extra term $kl/6$ pays for the shorter interval. Indeed $\Delta$
is $k/2$-Lipschitz in the logarithm to base two of the squared
width. This follows by subtracting two translates of the same
nondecreasing $k/2$-Lipschitz function. The allowed phases modulo
one leave a gap of length $l$. If $0<a_*<k/2$, choose a width at
which $\Delta=a_*$, then increase its log squared width by at most
$l$ to an allowed phase. Some point of the resulting grid is a
permitted root. At the chosen transition point,
$a_*\le\Delta\le a_*+kl/2$. Up to and including this point the
remaining levels cost at most
$ck+(a_*+kl/2)/2+M=H$ up to vanishing errors. Later levels follow
from the binary recurrence by induction, taking the maximum with
the separate direct bounds. For $a_*\le0$ the binary recurrence
works immediately from a directly bounded first level. For
$a_*\ge k/2$ the ternary bound works throughout. In the case
where the first level itself needs the transition estimate one
also checks $d_0<a_*$, since then $b\ge1/2$ gives $\Delta_0\le d_0$.

Thus it suffices to add the trial exponent to every direct bound
and to each row defining $H$ before taking their maximum.
The phase calculation uses the actual common tolerance bound,
or an inverse-polynomial guess of it. Interpolation of a trial
rate against a tolerance coefficient is applied only to these
final sums. The guard on $a_*$ uses the unmodified tolerance bound.

For the hot interval the guard is checked on the rows for $i=1$
at $\beta$ and $.77$. The other row of $H$ satisfies it automatically.
Indeed $V\le J+\theta<.113$, $J<.0172$, $k>.809$, $A<.026$ and
$E/p_0\le E_0/q<.191$, so that
$d_0+(.191+.052+.113)/6<.27669k$. The direct bounds for later
levels are propagated by taking the maximum with $H$.
The bound $.72331$ rounds $(1+2c)/3$ upwards.

\paragraph{Minimum search and leaves.}

For the unfiltered minimum search use root $w/8$ on the same grid.
Its root rate is at most $ck+J$. At internal levels $i\ge1$ of the
original grid its initial term $2^{-i-6}y_{-10}$ is dominated by
the main tree's term. At $i=-5$ the increment and the initial
mass are at most $J$, giving rate at most $ck+J+o(1)$. At
$-4\le i\le0$ the rate is at most $ck+\theta/2+J/4+o(1)$,
since $\Delta_i\le\theta$ and $y_{-8}\le J$. These rates are
below $.641$ by $\theta\le .09502$ and $J<.0172$.
We have $U_b\le4(.191+.052)$ and
$U_b+y_{-2}\le4(.191+.052)+.0172+3\delta<1.6$ by the dyadic drops.
All widths $w$ are at most $v$, so the required depth is available.
Use $.641+T$ for the preliminary and leaf computations.

\paragraph{Combining the costs with the trial count.}
In an internal row of the first window, let $u$ be the coefficient
of $E_0$ in the cost before trials. Here $0\le u\le1$ since $r\le2q$.
Use $t'=2-u$ in~\eqref{eq:T} to obtain
\[
 \tau+uE_0\le\lambda+2\alpha a+
 \mathcal C_\alpha((2-u)q)-(1-u)D_*+o(1).
\]
This choice is made for each inequality separately. All choices
bound the very same trial count. The guard, which has no trial cost,
uses the original upper bound $E^+$. In the second window use
$t'=2$ and $E/p_0=s_*/q\le D_*/q$. Every first-window row is
then constant or decreasing in $D_*$ and every second-window row
increases. A guard is put on the same scale by adding the test
threshold to its left side minus its right side.

\subsection{Finite verification}
Use threshold $h_0=.9049$. The verifier's columns
\texttt{q,r,m,j,a} denote $q,r,\beta$, a flag for the plain
dyadic table, and $\alpha$ in this order. The letter $m$ in
a code setting denotes the left endpoint, independently of
the log count in~\eqref{eq:cross}. For a fixed setting, evaluate both
branches of $\lambda=\max(\delta-\alpha a,\ell_q)$. A failure for
the actual $\lambda$ is included in this union. For a fixed branch,
if both windows fail, there are rows $A_0+v_0D_*$ and $A_1+v_1D_*$
at least $h_0$, with $v_0\le0<v_1$. Consequently one of the affine
objectives
\[
                  (v_1 A_0-v_0 A_1)/(v_1-v_0)
\]
is at least $h_0$. This includes the constant first rows.
All variables $(f,x,\theta,R,P,Z,W,V,J,u)$ lie in the unit box.
The code imposes~\eqref{eq:profiles}, the additional inequalities from the
dual potential and both comparison prefixes, and the dyadic drop constraints. These constraints
are used in the limit. The strict finite margins absorb vanishing
errors by compactness, since the finite families of affine forms
are continuous.

The verifier uses the following rule to rule out simultaneous
nonnegativity of affine forms, including the profile constraints.
For a nonzero nonnegative integer combination $b_0+\sum b_i x_i$
it suffices that $b_0+\sum\max(0,b_i)<0$. A floating-point solver
proposes the weights. This last test uses exact rational arithmetic.
We drop a candidate objective only if this rule precludes both
reaching threshold and dominating all already retained candidates.
If a setting fails, some retained candidate must therefore attain
a maximum at least $h_0$. Branch on its identity, adjoining its
threshold inequality and its comparisons with all retained rivals.
At each node either the same rational test succeeds or the check
continues with every branch of another setting. A surviving complete
branch would cause the verifier to fail.

The code checks logarithmic roundings by integer powers. It uses
$10^{-5}$ downward precision for the fractional logarithms in the
extra secants, $10^{-4}$ upward precision for the half logarithm of
the Fourier charge and upward rounding for the phase penalties.
The geometric constants use elementary series bounds. With the
71 listed settings a run made 27190 linear-programming tests, including
pruning, and closed 1344 terminal branches. Every terminal normalized
residual was below $-1.3\cdot10^{-6}$. The branch counts may vary with
the proposed weights. This proves the numerical implication used in
the projected search.

\subsection{The initial large-mass case}\label{sec:initial}
When $z_0>1-f-\delta$ at $v_0$, set $a=f$, $A=\eta$,
$q=1$, $\alpha=0$, $v=v_0$ and $\lambda=\delta+2\eta$.
We have $H(1)\ge1-f-\delta-\eta$. The first crossing gives
$E\le\delta+4\eta+o(1)$. Use the first window alone, with $t'=1$
and the first collision charge in~\eqref{eq:T}. Thus
$\tau+E\le\delta+5\eta+o(1)$. Take $w=v$ so
$u_X+u_Y\le E/2+A+o(1)$. Find both minima and generate complete
lists, then filter before lifting. For $f\ge.20$ the shifted-list
method costs rate $\le.80+\delta+9\eta<.896$ including trials.
Otherwise use the tree on the starting grid. As in the additional
projection for a random half-coset, $D'_i\le(1+c)k/2$ on any grid.
The internal costs with trials are bounded by $.793+\delta+9\eta<.889$.
The unfiltered roots and baseline searches fit the same limits.

For the lifts allocate filter bits to the larger tolerances first.
One split leaves both discounted tolerances at most
$\max(0,u_X+u_Y-p)+o(1)$ by clipping. The expected rate including
trials and full scans is at most
\[
 .585+f+\eta+\max\{\tau,\lambda+2\eta\}+o(1)<.901,
\]
since $p\ge E+\tau-\lambda-o(1)$. The ordinary table has setup
rate at most $2.585\cdot .22<.569$. Use the same interleaving
and scan with $\alpha=0$, paying the full rate $a$ per distinct
repair. This case uses no recursion or short tables.

\subsection{Algorithm, probability and bit complexity}
We collect the steps to make clear which of the quantities in the
proof are known to the algorithm.
\begin{enumerate}
\item Obtain $Q_0,v_0,F_0$ and, when needed, $G,S$ by
Lemma~\ref{lem:gap}. Attempt the direct list and its exact lifts.
Also attempt the initial large-mass case.
\item When $f<.20$, try each possible first expensive internal level
with $\theta\le\delta-f+o(1)$ and $v<S/2^7$. Determine $\theta$ by
centered sampling with inverse polynomial slack. Compute the second
projection inside $G$. Try all certified settings and both
windows. Guess the two endpoints and $D_*$ on a mesh of width $1/n$ before choosing a phase.
Use centered estimates and these guesses to compute the grid. Keep
the guess and the grid fixed across parity trials. Skip parameters well outside the displayed
bounds, using inverse polynomial slack for estimates.
\item Guess the projected squared minimum, the two dyadic bins, and
the fiber parameters of Lemma~\ref{lem:shorttable}. Guess a power-of-two
trial count within a factor two
of $n^2 2^{\tau n}$. For each uniform trial find the two child minima,
try the eligible tolerances, and interleave the filter splits for each
tolerance pair. Prepare the resulting exact lifts and heap rows.
\item Merge the rows for the current global guesses. Run this scan
and the other attempts with separate work caps. Return the best genuine
lattice point found, including zero as a fallback.
\end{enumerate}
Centered quantities used to choose the grid can be estimated to
inverse polynomial precision before any trial. For $D_*$, $E$ and the
tolerances, upper guesses to mesh $1/n$ on a fixed bounded interval
suffice. For the squared minimum the range from the terminal quotient
has $O(n)$ grid values with an absolute constant depending on the maximum
tree depth. With $f\ge .20$ use exact CVP on the quotient directly.
Multiplicity and trial exponents have bounded ranges and require only
polynomially many guesses. All bounds on ranks, depths and widths are
tested with slack on the valid parameters, or one can use slightly
larger fixed ranges. If an estimated grid transition is unusable, its
attempt may abort.

For the comparison fix a valid choice of the global parameters before
drawing the parity trials. The centered kernel chains may be shared
across shifts. There are only polynomially many distinct chains, and
\eqref{eq:treekernel} fails with probability $2^{-\Omega(\sqrt n)}$
per chain. Conditional on good geometry and chains, fixed-shift coverage
uses fresh offsets and fresh batches in each repetition. The number of required labels,
trial counts and tree calls in the analytic comparison is at most
$2^{O(n)}$ up to polynomial input factors. For
example the number of labels in a root window is at most
$2^{nu}Z_s$, and $Z_s\le2^{kn}Y_s$. The coupling loss
$2^{-1.8n}$ in a filtered leaf is charged once per tree leaf. The number of such leaf calls needed for the valid
comparison is bounded by $2^{Tn+o(n)}\poly(B)$ with $T<.264$,
or by the smaller initial-case estimate. The extra invocation for the
terminal quotient increases this count by only $2^{o(n)}\poly(B)$,
since it uses one additional fixed depth with subexponential repetitions.
For a sufficiently small fixed $\xi>0$, whenever $B>2^{\xi n}$ apply
the exact algorithm of~\cite{ADS} directly, absorbing $2^{.095n}$
in the input polynomial. The number of algorithmic repetitions and the
degrees of all input polynomials are fixed before choosing $\xi$.

Amplify exact CVP calls to error $e^{-\Omega(n^2)}$ by returning
the best genuine point over independent runs. Use the same precision,
tail and bit conventions as in Sections~\ref{sec:geometry}
and~\ref{sec:adsd}. Membership and ordering are checked with rational
arithmetic. Common coordinates are retained for projections. All
address lengths and arithmetic operands have polynomial bounds. Count
bit operations with random access, including address costs. Invalid
guesses, representation overflows and timeouts terminate the affected
attempt. Fixed small ranks can use~\cite{ADS}.

\paragraph{Finite recursion and caps.}
The only recursive calls are the marked repairs in the projected
search, at rank $a n\le2.002\delta n+o(n)<.191n$.
Count the repairs using a reference rate $.9051a$ when
$\alpha=.0949$. When $\alpha=0$ use the ordinary exact algorithm
at rate $a$. By~\eqref{eq:scan}, the direct bound
$1-\delta+\eta$, and the threshold $.9049$, every relevant reference
rate is below $.904981$. The setup exponent for the short tables
is at most $4.585\cdot .191<.876$. The centered preparations are
global and the baseline on the terminal quotient costs at most
$.78$ when computed for the original target.

Use the exact algorithm of~\cite{ADS} at depth zero. For
$j=1,\ldots,6$ use our construction with repairs of depth $j-1$.
At depth $j$ cap each attempt, separately for preparing and scanning,
at rate
\[
 b_j=.904981+.0949\,(.191)^j ,
\]
times a sufficiently large input polynomial. Indeed with $b_0=1$
the additional exponent for a repair is at most
$a(b_{j-1}-.9051)_+$. At $j=1$ the original reference inequalities
have a strict margin, and thereafter
$(b_{j-1}-.9051)_+\le .0949\,(.191)^{j-1}$. Thus the relevant expected
rates lie strictly below the caps. The claim is inductive. Each
successful smaller-rank procedure is amplified to error
$e^{-\Omega(n^2)}$ with the current parent parameter $n$, keeping the
best genuine vector. Small ranks use a fixed-rank procedure or
amplified exact CVP, contributing only a constant for bounded ranks.
The recursion depth is fixed, so polynomial bit growth, amplification,
and the number of guesses at each stage contribute only a fixed
polynomial in the input length and subexponential factors.
The earlier convention for unusually long inputs may be applied at
each invocation using its own rank.

Compare with ideal lists through the first witness key, counting
all splits for the inspection bound. Do not condition the expected
work on a successful offset, parity or choice of split. Markov's
inequality gives an $o(1)$ probability of a premature relevant timeout.
A union bound covers failures of the amplified calls, including
repairs initiated adaptively with fresh randomness. It suffices to
charge errors up to the deterministic caps. Combining the exceptional
events gives success probability at least $2/3$ for all sufficiently
large ranks. The outer bound $b_6<.905$ suffices for time, and
charging every memory write gives the same space bound.
This completes the proposed argument for Theorem~\ref{thm:main}.\qed

\section{A limitation of the lifted root estimate}
We can quantify how much room remains for tuning the present
inequalities. Consider the affine rate test as a relaxation, with
$\delta$ now variable in $[0,.10]$. Keep the other coefficients
fixed, including $\alpha\le.0949$. The direct estimate charges at
least $1-\delta$. For $\delta\ge .09655$, use the profile
\[
 f=0,\quad x=1.5\delta,\quad\theta=\delta,\quad
 Y(2^j)=\delta\big(.03+.25(5-j)\big)\quad(0\le j\le5),\quad u=R .
\]
This point meets all the profile constraints, including the two
comparison-prefix bounds. They are affine in $\delta$ and the
verifier checks both endpoints. Set $D_*=0$ in testing the affine
rows. Both secant tables dominate $\delta(.03+.25(5-\log_2 t))$
for $t\ge1$. Indeed the five dyadic drops coincide, so the extra
nodes lie on this graph up to outward rounding, and the graph is
convex. The constant tail at $J$ also dominates it.

Since $\sum_{j\ge1}j2^{-j}=2$, the table bound for $S(b)$ is at least
$\delta(.03+.25(3-\log_2 b))$ for every $b\ge1/2$. Also
$L\ge\delta-.0949x$ and $E^+\ge0$. For the latter, when $q<2$ use
$Y^+(q)\ge P$ and $\ell_q/q\ge\ell_1$, and otherwise use
$\ell_q/q\ge\ell_1+P/2$. Hence in either window the unbalanced
root row of the verifier is at least
\[
 .584963+\delta\big(1.5(1-.0949)+1+.03+
              .25(3-\log_2 b)+.1381\cdot1.5 b\big).
\]
The coefficient of $\delta$ is minimized at
$b=.25/(.1381\cdot1.5\ln2)$, where it exceeds $3.29831$.
Consequently the larger of the direct estimate and the worst
unbalanced row, even after optimizing the settings on each profile,
is bounded below in this relaxation by
\[
 \min_{0\le d\le.10}\max\{1-d,\ .584963+3.29831d\}>.90344.
\]
For $d<.09655$ the direct estimate alone suffices.
At $\delta=.10$ the excess in this one row over the target $.900$
is greater than $.01479$, even at the best continuous phase. If
only the per-label table cost changes, a saving of more than
$.01479/.15=.0986$ bits per discarded dimension is necessary on
this profile. Improving just the phase grid or trial count cannot
suffice. Another way forward would be to exclude such profiles.
This calculation supplies no lower bound for CVP itself. We make
no claim that an actual lattice realizes the test profile.

\appendix

\section{An even slicing estimate by higher transport tests}\label{sec:km}
We give a refinement of the even argument of Kipp and Milman~\cite{KM}.
The constants below use their Gaussian transport identity and two
additional powers of the transport Jacobian.
\begin{lemma}\label{lem:km}
For any centrally symmetric convex body $K$ in dimension $d\ge1$,
with uniform probability measure and covariance $\Sigma_K$,
\[
 L_K^2:=\frac{(\det\Sigma_K)^{1/d}}{\operatorname{vol}(K)^{2/d}}
 <.090 .
\]
\end{lemma}
\begin{proof}
Translate to symmetry about the origin. For an even log-concave
probability density with covariance $\Sigma$ and differential entropy
$h$, consider $h-\tfrac12\ln\det\Sigma$, invariant under invertible
linear maps. We first use the smooth uniformly convex approximation
of~\cite[Eq.~(2.1) and Appendix~A]{KM}. In the position of their
Lemma~2.1 the convex-gradient transport $T$ from the standard Gaussian
has symmetric positive definite Jacobian $\tau$ with $\E\tau=I$.
Expectations here are Gaussian. The map is odd, $\tau$ is even, and
$\tau,\tau^{-1}$ are bounded in this approximation. Their
change-of-variables identity gives
\[
 h=\tfrac d2\ln(2\pi e)+\E\ln\det\tau.
\]
Write $m_j=d^{-1}\E\tr(\tau^j)$, $v=m_2-1$, $u=m_3-1$.
Both $u,v$ are nonnegative by convexity and $m_1=1$.

\paragraph{Tests of degrees zero through four.}
Use the identity $I-\mathcal L\tau=P+Q$ of~\cite[Eqs.~(2.7)--(2.9)]{KM},
where $P\succeq0$, $Q_{ij}=\tr(\tau^{-1}\partial_i\tau\,
\tau^{-1}\partial_j\tau)$, and
$\E[(\mathcal L f)g]=\E\langle\tau^{-1}\nabla f,\nabla g\rangle$.
At a point choose fixed orthonormal coordinates diagonalizing $\tau$.
Write $C_{ijk}=\partial_i\tau_{jk}$, symmetric in all three indices
as the third derivative of the transport potential, and
$(a,b,c)=(\lambda_i,\lambda_j,\lambda_k)$ for the corresponding
eigenvalues. For a function $F$ of three positive arguments put
\[
 \mathcal I(F)=d^{-1}\E\sum_{i,j,k} C_{ijk}^2 F(a,b,c).
\]
We may replace $F$ by its average over any permutations forming a
group, since each permuted sum is the same. In particular write
$\langle F\rangle$ for the average over the six permutations.

Multiply the identity by $\tau^j$, take traces and integrate, using
$\tr(\tau^jP)\ge0$. For $0\le j\le4$ this gives
\[
 m_j\ge \mathcal I(A_j),\qquad
 A_j=\frac{a^j}{bc}+\frac{1}{c}\frac{a^j-b^j}{a-b}.
\]
All divided differences have their continuous values at equal
arguments. The first term comes from $Q$, the second from the
derivative of the matrix power in integration by parts. The index
$j$ on $A_j$ denotes the degree, independently of summation indices.
These tests are justified by the cutoff argument
of~\cite[Appendix~A.1]{KM}. In fact the trace test gives
$\E\tr Q\le d$ and hence $\E\|\nabla\tau\|_{\rm HS}^2<\infty$
by the upper bound on $\tau$. The powers and their derivatives as
matrix functions are bounded on the spectral interval. Thus the
cutoff derivative term vanishes by Cauchy--Schwarz and the integrated
terms pass to the limit just as for the quadratic test.

The symmetrized coefficients satisfy
\[
 \langle A_0\rangle=\langle 1/(ab)\rangle,\qquad
 \langle A_1\rangle\ge2\langle 1/a\rangle,\qquad
 \langle A_j\rangle\ge(j+1)\langle a^{j-2}\rangle\quad(2\le j\le4).
\]
For degree one use $\sum_{\rm cyc}a^2\ge\sum_{\rm cyc}ab$.
For the remaining degrees multiply by $abc$. The monomials on the
left have exponents $(j+1,0,0)$ and $(j-r,r+1,0)$ for
$0\le r\le j-1$. Each sorted triple majorizes $(j-1,1,1)$ for
$j=2,3,4$, since its largest entry is at least $j-1$ and its last
entry is zero. Muirhead's inequality gives the claim after averaging.
Equivalently, the permutation average of a monomial is a convex
symmetric function of its exponents.

\paragraph{Two matrix variances.}
Write $\mathcal V(B)=d^{-1}\E\|B-\E B\|_{\rm HS}^2$.
The even Gaussian Poincar\'e inequality applied entrywise to $\tau^2$
gives
\[
 \mathcal V(\tau^2)\le\tfrac12\mathcal I((a+b)^2)
 \le2\mathcal I(a^2)\le\tfrac25m_4.
\]
The block matrix
\[
 \begin{pmatrix}I&\E\tau^2\\ \E\tau^2&\E\tau^3\end{pmatrix}
 =\E\left[\binom{I}{\tau}\tau\begin{pmatrix}I&\tau\end{pmatrix}\right]
 \succeq0
\]
has Schur complement $\E\tau^3-(\E\tau^2)^2\succeq0$. Therefore
$m_4\le\tfrac25m_4+m_3$, or $m_4\le5m_3/3$.

Let $H=\log\tau+\lambda\tau+\mu\tau^2$ with $\lambda,\mu\ge0$ and
$\ell=(\ln a-\ln b)/(a-b)$. The divided-difference formula
of~\cite[Section~3]{KM} and even Poincar\'e give
\[
 \mathcal V(H)\le\tfrac12\mathcal I\big((\ell+\lambda+\mu(a+b))^2\big).
\]
We have $\ell^2\le1/(ab)$ by Cauchy--Schwarz in the integral
of the reciprocal along $[a,b]$, and $\ell\le(1/a+1/b)/2$ by convexity.
Thus $\mathcal I(\ell^2)\le1$ and $\mathcal I(\ell)\le1/2$.
For the mixed term set $D=\sum_{\rm cyc}(a/b+b/a)\ge6$. Then
\[
 \sum_{\rm cyc}\ell(a+b)\le3+D/2\le\tfrac23(3+D)
 \le\tfrac23\sum_{\rm cyc} A_2,
\]
since $\sum_{\rm cyc}a^2/(bc)\ge3$. Consequently
$\mathcal I(\ell(a+b))\le2m_2/3$.
Also $\mathcal I(1)\le m_2/3$ and
$\mathcal I(a+b)\le m_3/2$. Expanding the square and using the
fourth-moment bound gives
\[
 \mathcal V(H)\le R:=\tfrac12+\tfrac\lambda2+
  \tfrac{\lambda^2+4\mu}{6}m_2+
  \left(\tfrac{\lambda\mu}2+\tfrac{2\mu^2}3\right)m_3.
\]

\paragraph{Entropy.}
For $t>0$ the scalar bound
$t\ln t-t+1\ge3(t-1)^2/(2(t+2))$
follows by matching value and derivative at one and using
$1/t-27/(t+2)^3\ge0$. For $P_3(t)=.7068-1.6158t+1.1016t^2-.1944t^3$, we have
\[
 \frac{3(t-1)^2}{2(t+2)}-P_3(t)
 =\frac{.1944(t-1/2)^2(t-4/3)^2}{t+2}\ge0 .
\]
Averaging over the eigenvalues therefore yields
$d^{-1}\E\tr(\tau\log\tau)\ge -.0018+1.1016v-.1944u$.
Now
$d^{-1}\E\tr((\tau-I)H)\le\sqrt{vR}$ by centering $H$ and applying
Cauchy--Schwarz. Also $d^{-1}\ln\det\Sigma\le\ln(1+v/3)$
as in~\cite[Eq.~(4.3)]{KM}. Indeed $T(z)-z$ is odd and orthogonal to
all linear functions by Gaussian integration by parts and $\E\tau=I$.
Its Hermite expansion starts at degree three, so its squared
$L^2$ norm is at most $dv/3$. Trace and arithmetic-geometric mean
give the assertion. Concavity of the logarithm, using its tangent at $1/.948$, gives
$\tfrac12\ln(1+v/3)\le .158v+.00071$.
Indeed $-\ln(1-t)-t\le t^2/2+t^3/(3(1-t))$ at $t=.052$.
Combine these estimates and use $\sqrt{vR}\le(sv+R/s)/2$ for $s>0$.
With $(\lambda,\mu,s)=(.65,.213,2.68)$ we obtain
\begin{align*}
 \frac{\tfrac12\ln\det\Sigma-\E\ln\det\tau}{d}
 &\le\frac{sv+R/s}{2}-\lambda v-\mu(u-v)
     +.00251-.9436v+.1944u\\
 &=\frac{17255119}{80400000}-\frac{7799v}{8040000}
   -\frac{9u}{214400}<.2147.
\end{align*}
The resulting affine-invariant lower bound
$h-\tfrac12\ln\det\Sigma\ge d(\tfrac12\ln(2\pi e)-.2147)$
passes to even log-concave measures by the approximation
of~\cite[Appendix~A.2]{KM}. For the uniform law $h=\ln\operatorname{vol}(K)$,
giving $L_K^2\le e^{.4294}/(2\pi e)<.090$.
\qed\end{proof}

\end{document}